\documentclass[10pt,journal,letterpaper]{IEEEtran}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={When a Larger Alphabet Hurts: Exact List-Recovery Rates of Additive Codes with One or Two Extra Outputs},
 pdfauthor={Kevin Cui},pdfsubject={Coding theory},
 pdfkeywords={List recovery, additive codes, folded Reed-Solomon codes, average-radius list recovery, subspace designs, caching},
 pdflang={en-US},pdfdisplaydoctitle=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\AAc}{\mathcal A}
\newcommand{\one}{\mathbf 1}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Rav}{R_{\mathrm{av}}}
\newcommand{\Rord}{R_{\mathrm{ord}}}
\begin{document}

\title{When a Larger Alphabet Hurts: Exact List-Recovery Rates of Additive Codes with One or Two Extra Outputs}
\author{Kevin Cui}
\maketitle

\begin{abstract}
Can enlarging a finite-field alphabet from 65,536 to 65,537
strictly shrink the largest list-recoverable additive code,
or split ordinary from average-radius capacity? Yes: we
determine the exact large-alphabet limiting rates of additive
codes for every fixed input list size \(m \ge 2\), output cap
\(L \in \{m+1, m+2\}\), and error fraction \(\rho \in [0,1]\)
under both criteria, and prove that at length five with input
size two, output cap four, and one error per word, an alphabet
of size 65,536 supports an additive code of size at least
\(2^{33}\) whereas 65,537 permits at most \(65537^2\), with
the size ratio diverging along prime powers \(q < q'\)
satisfying \(q'/q \to 1\). Across these two lines, the
ordinary and average-radius rates coincide everywhere except
at \((m,L)=(3,4)\) (separated by \(1/30\) at \(\rho = 1/15\))
and \((m,L)=(2,4)\) (where the ordinary rate also separates
characteristic two from odd characteristic); random scalar
linear codes and explicit folded Reed--Solomon codes attain
every limit. The proofs bound the dimensions spanned by
directions losing two or three projected values via coordinate
compression, while the matching converses force collisions
across arbitrarily dependent coordinate maps via minimum
rank-deficiency selection and swap connectivity. For binary
linear encoders of two sufficiently large packets at zero
error, an extension-field strict intersection lemma and a
weight-four affine-relation decomposition determine, for
\(m \ge 4\), the exact coordinate thresholds \(b > (6m+3)/5\)
for output cap \(m+1\) and \(b \ge 2m\) for cap \(m\), yield
exact worst-case joint success probabilities in one-round
caching, and resolve four-symbol lists at lengths six and
seven for every packet size. All general theorems are proved
analytically, and eleven offline Python suites reproducing the
finite enumerations and checks are bundled in \texttt{anc/}.
\end{abstract}


\section{Introduction}\label{sec:intro}

Enlarging a code's alphabet can never hurt unrestricted codes,
yet for additive codes in list recovery it can shrink the
maximum code size sharply: at length five with two-symbol
input lists, output cap four, and one error per word, the
field of size \(65\,536\) supports an additive code of size at
least \(2^{33} = 8\,589\,934\,592\), whereas the larger prime
field of size \(65\,537\) permits at most
\(65\,537^2 = 4\,295\,098\,369\). Ordinary and average-radius
list-recovery capacities can likewise separate over
arbitrarily large lengths and alphabets. With three-symbol
input lists, output cap four, and error fraction \(1/15\), the
limiting rate of additive codes is \(11/30\) when each
candidate has its own error bound, but falls to \(1/3\) when
every five codewords must have \emph{average} disagreement
greater than \(1/15\)---a gap that already appears with
integral error budgets. Reducing the input lists from three
symbols to two exposes a characteristic split as well: at
error fraction \(1/5\), the ordinary limiting rate is
\(19/45\) in characteristic two and \(2/5\) in odd
characteristic. We resolve the entire two-line landscape
\(L \in \{m+1, m+2\}\) for arbitrary additive codes, showing
that \((m,L)=(3,4)\) and \((2,4)\) are the only pairs where
ordinary and average-radius rates diverge, and pinning down
the sharp zero-error coordinate thresholds for binary
two-packet encoders.

We study codes of length \(b\) over a finite field of size
\(q\). The rate is the logarithm to base \(q\) of the number
of codewords divided by \(b\). Additive codes are subgroups
under coordinatewise addition. Fix input lists of at most
\(m\) symbols per coordinate. A symbol outside its list is
an error. Ordinary list recovery with output cap \(L\) requires
that at most \(L\) codewords have at most \(\rho b\) errors,
for every choice of the input lists. Average-radius list
recovery requires that every \(L+1\) distinct codewords
have average error count greater than \(\rho b\), a stronger
condition. We consider \(L=m+1\) and \(L=m+2\). Write
\(s=L+1\) for the number of words witnessing failure.

\begin{theorem}[Large-alphabet rates]\phantomsection\label{thm:capacity}
Fix \(m\ge2,\ L\in\{m+1,m+2\}\), and \(0\le\rho\le1\).
As \(b,q\to\infty\), the maximum rates of additive codes
differ by \(o(1)\) from the following values \(\Rav,\Rord\)
for average-radius and ordinary list recovery respectively.
There is no growth condition linking \(b\) and \(q\).
The same asymptotic formulas hold for scalar linear codes.

\emph{One extra output.} For \(L=m+1\) put
\(h=\lfloor2L/3\rfloor,\ g=\lfloor4L/3\rfloor\). Then
\begin{align}
 \Rav &=\max\left\{0,\frac{2-s\rho}{g},
                          \frac{1-s\rho}{h}\right\},\label{eq:av}\\
 \Rord&=\begin{cases}
        \max\{\Rav,(1-4\rho)/2\}, &m=3,\\
        \Rav,&m\ne3 .
       \end{cases}\label{eq:ord}
\end{align}

\emph{Two extra outputs.} For \(L=m+2,\ m\ge3\), put
\(k=\lfloor L/2\rfloor\). Then
\begin{equation}\label{eq:twoextra}
 \Rav=\Rord=\max\left\{0,\frac{3-s\rho}{\lfloor3L/2\rfloor},
                                 \frac{2-s\rho}{2k}\right\}.
\end{equation}

\emph{Two input symbols and four outputs.} For \(m=2,L=4\)
write
\[
 u=\frac{3-5\rho}{5},\quad v=\frac{2-5\rho}{3},\quad
 w=\frac{6-11\rho}{9},\quad z=1-3\rho .
\]
The rates are
\begin{equation}\label{eq:fivecap}
\begin{aligned}
 \Rav&=\max\{0,u,v\},\\
 \Rord&=\begin{cases}
 \max\{0,u,w\},&q\text{ even},\\
 \max\{0,u,\min(w,z)\},&q\text{ odd}.
 \end{cases}
\end{aligned}
\end{equation}
For all cases folded Reed--Solomon codes attain the
corresponding values along explicit alphabet sequences.
\end{theorem}

The form with \(o(1)\) permits the alphabet to alternate
between even and odd orders, in which case a single limit
need not exist in \eqref{eq:fivecap}. The estimates also
apply when the large-length upper and lower limits are
taken first at each fixed alphabet and the alphabet then
grows. The optimal rate at fixed small alphabet is not
determined here.

At zero error the answers are \(1/\lfloor 2L/3\rfloor\)
for one extra output and \(1/\lfloor L/2\rfloor\) for two,
with the single exception \(m=2,L=4\), where the rate is
\(2/3\). In comparison the unrestricted zero-error rate is
\((L+1-m)/L\)~\cite{BCPZ}. For a growing input list size
after the large-alphabet limit, the ratio of the additive
rate to the unrestricted rate tends to \(3/4\) for one
extra output and \(2/3\) for two.

The ordinary and average-radius rates agree throughout
the range studied here except at \((m,L)=(3,4),(2,4)\).
Figure~\ref{fig:gap} shows the first separation.
The maximum gap \(1/30\) there occurs at \(\rho=1/15\).
Section~\ref{sec:attain} gives a finite example with integral
error budgets. In the other exceptional case the ordinary
formulas in \eqref{eq:fivecap} recover a known characteristic
distinction for folded codes~\cite{SchubrFive} and extend it to
arbitrary additive codes.

\begin{figure}[!t]
\centering
\setlength{\unitlength}{1pt}
\footnotesize
\begin{picture}(240,190)
\put(30,18){\vector(1,0){197}}
\put(30,18){\vector(0,1){160}}
\put(30,184){\makebox(0,0){Rate}}
\put(234,18){\makebox(0,0){\(\rho\)}}
\put(30,8){\makebox(0,0){0}}
\put(110,8){\makebox(0,0){\(1/15\)}}
\put(150,8){\makebox(0,0){\(1/10\)}}
\put(210,8){\makebox(0,0){\(3/20\)}}
\put(25,18){\makebox(0,0)[r]{\(1/4\)}}
\put(25,48){\makebox(0,0)[r]{\(3/10\)}}
\put(25,68){\makebox(0,0)[r]{\(1/3\)}}
\put(25,88){\makebox(0,0)[r]{\(11/30\)}}
\put(25,168){\makebox(0,0)[r]{\(1/2\)}}
\linethickness{0.25pt}
\multiput(30,48)(4,0){30}{\line(1,0){1}}
\multiput(30,68)(4,0){20}{\line(1,0){1}}
\multiput(30,88)(4,0){20}{\line(1,0){1}}
\multiput(110,18)(0,4){18}{\line(0,1){1}}
\multiput(150,18)(0,4){8}{\line(0,1){1}}
\thicklines
\put(30,168){\line(1,-1){120}}
\put(150,48){\line(2,-1){60}}
\multiput(30,168)(2,-2.5){40}{\circle*{1.5}}
\multiput(110,68)(2.5,-1.25){16}{\circle*{1.5}}
\put(110,68){\circle*{3}}
\put(110,88){\circle*{3}}
\put(150,48){\circle*{3}}
\put(122,157){\line(1,0){24}}
\put(151,157){\makebox(0,0)[l]{Ordinary}}
\multiput(122,143)(3,0){9}{\circle*{1.5}}
\put(151,143){\makebox(0,0)[l]{Average-radius}}
\end{picture}
\caption{Limiting rates for three input symbols and four output
words. The plot shows \(0\le\rho\le3/20\). From \(1/10\)
to \(2/5\) both curves follow \(2/5-\rho\), then vanish.}
\label{fig:gap}
\end{figure}

\subsection{Nonmonotonicity in the alphabet size}

The restriction to additive codes has a concrete consequence
at length five. For an alphabet of prime-power size \(q\)
let \(M(q)\) be the largest size of an additive code with
\(b=5\), \(m=2\), \(L=4\), and at most one error per word
in ordinary list recovery.

\begin{theorem}[Five coordinates]\phantomsection\label{thm:fixed}
For every odd prime power \(q\ge9\), \(M(q)=q^2\).
For \(d\ge14\),
\begin{equation}\label{eq:fixedbound}
 \left\lfloor\frac{7d-11}{3}\right\rfloor
     \le \log_2 M(2^d)\le\left\lfloor\frac{7d}{3}\right\rfloor .
\end{equation}
The upper bound is attained for every sufficiently large
multiple of three. In particular,
\[
         M(65536)\ge2^{33}>65537^2=M(65537).
\]
There exist prime powers \(q<q'\) with \(q'/q\to1\)
and \(M(q)/M(q')\to\infty\).
\end{theorem}

Theorem~\ref{thm:fixed} is proved in Section~\ref{sec:fixed}.
Keeping the length at five gives a limiting rate of \(7/15\)
in characteristic two as the packet dimension grows. In
contrast, \eqref{eq:fivecap} gives \(19/45\) when the length
also grows. The two limits describe different questions.

\subsection{A finite-length counterpart}

The large-alphabet rate leaves open a short-code question.
Encode two packets of \(d\) bits into \(b\) packets of \(d\)
bits by arbitrary binary linear maps. At zero error let
\(L_m\) be the maximum number of inputs consistent with
lists of at most \(m\) symbols per coordinate. We count
distinct inputs, so the definition is meaningful even if
the joint map fails to be injective.

\begin{theorem}[Two packets]\phantomsection\label{thm:first}
Fix integers \(b\ge4\) and \(m\ge4\). For all sufficiently
large \(d\), the minimum possible \(L_m\) satisfies
\begin{equation}\label{eq:first}
 \min L_m\ \begin{cases}
 =m,& b\ge 2m,\\
 =m+1,&(6m+3)/5<b<2m,\\
 \ge m+2,&5b\le6m+3 .
 \end{cases}
\end{equation}
The bounds on the minimum are unchanged if every two
packets are required to determine the input. The threshold
\(2m\) for \(\min L_m=m\) also holds for \(m=2,3\).
\end{theorem}

Thus with \(m=8\), eleven coordinates are necessary and
sufficient to guarantee output size at most nine. A nonlinear
systematic code with ten coordinates suffices when the
alphabet is large. We give the comparison without requiring
pairwise recovery of the nonlinear code.
Section~\ref{sec:thresholds} proves the finite-length theorem
and derives a caching consequence. The construction at the
two exact values works simultaneously on all applicable
subsets of coordinates and after arbitrarily many repetitions.

\subsection{Method}

With one extra output a failure involves \(m+2\) inputs. At a
coordinate where all of them must fit in a list of size \(m\),
at least two distinct pairs must share symbols within the
pairs. Their two differences can be independent, costing
two dimensions of a coordinate kernel, or proportional,
costing only one. The second possibility gives a short
affine relation on the input points. A small number of
independent relations confines all such directions to a
space of low dimension. This yields a subspace condition
sufficient for list recovery and also bounds the number of
possible small witnesses for a random code.

For the converse we construct parallelograms on which an
entire group of coordinates has two collisions. The delicate
case occurs when exactly one point is left over. We specify
a different collision for that point at different positions.
A rank comparison allows all these equations to be solved
even in a code with highly dependent coordinates. When
\(m=3\) the leftover point is alone on one side of every
such collision. It cannot absorb any of the omissions at
these positions, accounting for \eqref{eq:ord}.

With two extra outputs, three pairs may be required.
We control two nested spaces of directions by compressing
the point set along independent axes. The equality case
describes which of the resulting connected components can
interact. For the converse, we arrange the points on a
cycle or on successive parallelograms sharing an edge.
A separate argument by exchanges between equal groups handles
the smallest chain.

At fixed length and with two input packets, a sharp result
requires strict inequalities on small binary subspaces.
A counting argument over an extension field gives these
inequalities. A further decomposition of the weight-four
affine relations bounds the number of kernels that can
use a repeated direction. Both the integrality of dimension
and the binary field matter in \eqref{eq:first}.

\subsection{Related work}

The list-recovery problem has several distinct asymptotic
regimes~\cite{RV}. Brakensiek, Chen, Putterman, and
Zhang~\cite{BCPZ} establish the generalized Singleton rate
for unrestricted codes at fixed input and output bounds.
Lower bounds for linear codes and near-capacity list
recovery are studied, for example, in~\cite{LS}. Here the
input and output bounds are fixed before increasing the
length and alphabet, and the converse covers all additive
codes. We consider output bounds exceeding the input bound
by one or two.

Folded Reed--Solomon codes were developed for list decoding
by Guruswami and Rudra~\cite{GR}. We use the strong subspace
design argument of Guruswami and Kopparty~\cite{GK} and
the linear-algebraic interpolation method of Guruswami and
Wang~\cite{GWang}. Chen and Zhang~\cite{CZ} obtain the
folded-code tradeoff for input size two and output size
three, which is the first case of our formulas. Their
broader questions for output sizes of the form \(m^a-1\)
are studied in~\cite{CCSZ,Schubr}. In particular,
Schubr~\cite{Schubr} uses subspace certificates and
collections of coordinate squares with a common origin
for that regime. His separate analysis~\cite{SchubrFive}
determines, in particular, the ordinary folded-code
threshold for two input symbols and output cap four.
We address arbitrary input size on the two stated lines
and prove converses for all additive codes. This requires
control of dependencies among coordinate groups without
assuming an interpolation property of the code.

Subspace designs have also been applied to list recovery
through discrete Brascamp--Lieb inequalities~\cite{BCDZ},
to the transfer of local properties~\cite{BCDZlocal}, and
to algorithms for recovering lists~\cite{GG}. Here the
rank inequalities involve only the spans of at most three
differences per coordinate. This makes it possible to count
the relevant collision choices independently of the alphabet.

At zero error, the requirement \(L_m\le m\) means that on
every \(m+1\) inputs some coordinate is injective. For
scalar linear maps on a two-dimensional field space the
length \(2m\) is the classical optimal linear perfect hash
family size of Blackburn and Wild~\cite{BW}. The first
threshold of \eqref{eq:first} permits arbitrary binary
linear packet maps. The next threshold asks instead for
at least \(m+1\) distinct answers on every set of \(m+2\)
inputs at some coordinate. This changes the relevant
obstruction from a single collision to two collisions.

The application in Section~\ref{sec:thresholds} concerns
one receiver caching a description before learning its
request, as in sequential coding for computing~\cite{WLG}.
The joint success criterion counts inputs that could be
served under every possible request. An earlier
paper~\cite{Cui} studies this criterion for linear
requests and trees. Here a packing argument turns the two
exact list sizes into exact minimum success probabilities.

\section{The Case of One Extra Output}\label{sec:rate}

Let \(\mathbb F\) have size \(p\), a prime power. Consider
a linear encoder
\[
       x\in\mathbb F^n\longmapsto(\pi_i x)_{i=1}^b
                                  \in(\mathbb F^d)^b .
\]
The packet alphabet has size \(q=p^d\), the rate for an
injective encoder is \(n/(bd)\), and \(K_i=\ker\pi_i\).
All dimensions are over \(\mathbb F\) unless specified.
Taking \(p\) prime represents every additive code over a
finite field. Taking \(d=1\) includes ordinary scalar linear
codes over the alphabet field. The notation \((a)_+\)
means \(\max(a,0)\).

For either criterion and either output cap let \(A_q(b)\)
be the maximum additive rate with the given parameters,
and \(R_*\) the corresponding value in
Theorem~\ref{thm:capacity}. Set
\[
 J=\sum_{j=0}^{s-m}\binom{\binom{s}{2}}{j},\qquad
 \kappa=\begin{cases}
  \lfloor 2L/3\rfloor & L=m+1,\\
  \lfloor L/2\rfloor & L=m+2,\ m\ge3,\\
  1 &(m,L)=(2,4).
 \end{cases}
\]

\begin{theorem}[Finite rate estimates]\phantomsection\label{thm:rates}
For every prime power \(q\) and every \(b\ge1\),
\begin{equation}\label{eq:ratedown}
 A_q(b)\ge R_*-\frac{\log_q J}{\kappa}
                   -\frac{2s^2+\log_2 s+1+\kappa}{b\kappa}.
\end{equation}
This holds also for scalar linear codes. With a fixed
positive slack below \(R_*-(\log_q J)/\kappa\), independent
uniform linear maps achieve any positive such rate with
probability tending to one as \(b\) grows. For \(L=m+1\),
\begin{equation}\label{eq:rateup}
             A_q(b)\le R_*+\frac{5+2\log_q s}{b}.
\end{equation}
\end{theorem}

In particular at zero error and for \(0<\epsilon<1\) a
scalar alphabet of size \(q>J^{1/\epsilon}\) suffices to
attain rate \((1-\epsilon)R_*\) at all sufficiently large
lengths when \(\kappa R_*=1\). This covers both lines
except \((2,4)\). The alphabet bound is polynomial in \(m\)
for fixed relative loss. Obtaining this dependence requires
keeping the additive slack in the subspace certificates.
The estimates also apply to growing \(m\). For instance
at zero error and \(L=m+1\), if \(m\to\infty\),
\(m^2/b\to0\) and \(\log_q m\to0\), then
\(mA_q(b)\to3/2\), also for scalar linear codes.

In the remainder of this section \(L=m+1\) and \(h,g\)
are as in Theorem~\ref{thm:capacity}. We prove
\eqref{eq:rateup} and the subspace certificate for this
case. Section~\ref{sec:attain} proves \eqref{eq:ratedown}
for both output sizes at once.

\subsection{Converse by grouping coordinates}

Put \(D=\lceil\log_p(\binom{s}{2}+1)\rceil\).
Assume \(n\ge D\) and take \(k=\lfloor(n-D)/d\rfloor\).
For any group of at most \(k\) coordinates the common
kernel has dimension at least \(D\). Let
\begin{align*}
 f&=\min(b,hk),\\
 c&=\min(b-f,(g-2h)k),\qquad z=b-f-c .
\end{align*}
We shall construct \(s\) distinct inputs. On \(f\) coordinates
all \(s\) corresponding symbols fit in a list of size \(m\).
On a further \(c\) coordinates all but one fit. On the
remaining \(z\) coordinates we may omit any two. The total
number of omissions is
\begin{equation}\label{eq:omissions}
       c+2z=\max\{0,b-hk,2b-gk\}.
\end{equation}
For ordinary list recovery we also prescribe which words
to omit before constructing the inputs.

Write \(m+1=3u+v\) with \(v\in\{0,1,2\}\). We have \(h=2u\)
for \(v=0,1\), \(h=2u+1\) for \(v=2\), and \(g-2h\) is
one exactly for \(v=1\).

\emph{The full coordinates.}
Partition \(f\) coordinates into \(h\) groups of size at
most \(k\), allowing empty groups. When \(c>0\) their
choice will be made after reserving the \(c\) positions.
Use \(2u\) vectors \(x_j\), one in the common kernel of each
of the first \(2u\) groups. Pair them to form parallelograms
\[
          \{a,a+x_{2j-1},a+x_{2j},a+x_{2j-1}+x_{2j}\},
                     \qquad 1\le j\le u .
\]
Each of the two groups then has two disjoint equal-answer
pairs on that parallelogram, regardless of its origin \(a\).

For \(v=0\) take all origins zero. For \(v=2\) do the same
and add two vectors from the last common kernel. Together
with zero they have the same answer there. In both cases
we have \(s\) formally distinct points and \(c=0\).
We will ensure that they remain distinct after choosing the
vectors. This matters when \(D\) is small relative to \(m\).

For \(v=1\) use two origins, zero and a further vector \(y\),
including both points even when one supports no parallelogram.
Use all \(u\) parallelograms, sharing the origin within each
of the two parts. When \(u\ge2\) put at least one in each
part. For \(u=1\) use origin zero, leaving \(y\) alone.
This gives \(2+3u=s\) formally distinct points, each a
linear combination of the variables \(x_1,\ldots,x_{2u},y\).

\emph{The positions with one omission.}
Suppose \(c>0\), so \(v=1\), \(f=hk\), and \(c\le k\).
At each such position prescribe one word to omit and two
words, one in each part, to agree. Both prescribed words
must be retained. If both parts have size at least four
any omission is possible. For \(u=1\) the omitted word
must be among the four points of the parallelogram.

We must realize these choices even if coordinate constraints
are dependent. For a set \(I\) of coordinates let \(\pi_I\)
be their joint map and put
\[
           \Delta(I)=d\card I-\rank\pi_I .
\]
This quantity is nondecreasing under inclusion. Choose a set
\(T\) of \(c\) coordinates minimizing \(\Delta(T)=\delta\).
Partition \(hk\) of the remaining positions into \(h\) groups
\(G_j\) of size \(k\). Each has \(\Delta(G_j)\ge\delta\),
as is seen by taking any \(c\)-subset. Thus the available
space for each \(x_j\) has dimension at least
\(n-dk+\delta\ge D+\delta\).

At position \(i\in T\) the desired collision across parts
has the form
\[
               \pi_i y=\pi_i w_i(x_1,\ldots,x_h)
\]
for a prescribed linear combination \(w_i\). Membership of
the tuple of right sides in \(\operatorname{im}\pi_T\)
imposes at most \(\delta\) linear constraints on the product
of the available spaces. On the solution space every nonzero
scalar combination of the \(x_j\)'s still has image dimension
at least \(D\). Indeed before restricting, one nonzero
coefficient suffices to give image dimension at least
\(D+\delta\), and the restriction costs at most \(\delta\).
For any compatible values of these variables the solutions
for \(y\) form an affine space of dimension at least
\(n-dc\ge D\).

\emph{Keeping the inputs distinct.}
When \(c>0\) choose the tuple of \(x_j\)'s uniformly from
the compatible solution space, then \(y\) uniformly from
its solution coset. Every difference of two formal points
has probability at most \(p^{-D}\) of being zero. For a
difference involving \(y\) this follows by conditioning on
the other variables. For the others it follows from the
image dimension just proved. When \(c=0\), choose the
variables independently and uniformly in their prescribed
common kernels, using the full space for any free variable.
The same bound follows by conditioning on all but one
variable with nonzero coefficient. As
\(\binom{s}{2}p^{-D}<1\), a choice keeping the \(s\)
points distinct exists in every case.

\emph{Balancing omissions.}
For the average-radius requirement the total in
\eqref{eq:omissions} suffices. For the ordinary requirement
place the \(c+2z\) omissions cyclically among the \(s\)
words, with the two omissions at each of the last \(z\)
positions consecutive and hence distinct. This gives at most
\(\lceil(c+2z)/s\rceil\) per word, except possibly when
\(m=3\) and \(y\) is alone. In this exceptional case put
\[
       e=\max\{\lceil(c+2z)/5\rceil,\lceil(c+z)/4\rceil\}.
\]
Omit \(y\) at \(\min(z,e)\) of the last positions. Place
the remaining omissions cyclically among the four other
words. Their total is at most \(4e\), and two at one
position can again be consecutive. This gives at most \(e\)
errors per word.

Suppose \(k\ge bR_*+3\). Then \eqref{eq:omissions}
is at most \(s\lfloor\rho b\rfloor\). Indeed \(s/h\le5/2\)
and \(s/g\le1\), so the slack absorbs integer rounding in
both terms. When \(m=3\) under the ordinary requirement we
also have \(c+z=b-f\le4\lfloor\rho b\rfloor\) by the extra
term of \(R_*\) and \(h=2\). Thus the selected words fit
the relevant error budget, contradicting list recovery.
It follows that \(k<bR_*+3\) and
\(n<d(bR_*+4)+D\). Since \(D/d\le1+2\log_q s\),
this proves \eqref{eq:rateup}, also immediate when \(n<D\).

\subsection{The geometry of two collisions}

We next extract a subspace witnessing failure. For a finite
set of points \(A\), its difference space is the linear span
of all \(x-y\) with \(x,y\in A\). Its dimension is the
affine dimension of \(A\). An affine relation is a vector of
coefficients \((c_x)_{x\in A}\) with
\(\sum_x c_x=0\) and \(\sum_x c_x x=0\).

\begin{lemma}[Short relations]\phantomsection\label{lem:short}
Let \(A\) consist of \(s\) distinct points of affine dimension
\(r\) and let \(t=s-1-r\). For each \(i\) choose two distinct
unordered pairs of distinct points of \(A\). Write \(L_i\)
for the span of their two differences. There is a space
\(H\) in the difference space of \(A\), of dimension at most
\(2t\), containing all \(L_i\) of dimension one.
\end{lemma}

\begin{IEEEproof}
For a one-dimensional \(L_i\) the two differences are
proportional. This gives a nonzero affine relation on at
most four points, of weight three or four. When the pairs
share a point all three coefficients are nonzero since
the points are distinct. The entire affine relation space
has dimension \(t\), by adjoining a coordinate one to each
point. Select a basis of the span of these short relations
from among them. Each basis relation involves points whose
difference space has dimension at most two. Let \(H\) be
the sum of these spaces.

Join points lying together in a basis support. Each chosen
short relation is a combination of the basis relations
and can have nonzero coefficients in only one connected
component. Otherwise its restriction to each occupied
component would itself be a nonzero affine relation,
of weight at least three, whereas its total weight is
at most four. Any two points in a component differ by
a sum of differences along a path, hence by a vector in
\(H\). This proves both assertions.
\end{IEEEproof}

\begin{lemma}[A subspace certificate]\phantomsection\label{lem:ratecert}
Fix \(0\le\eta\le bR_*\) with \(R_*>0\) and set
\(\omega=h(bR_*-\eta)\). Suppose there are \(s\) distinct inputs whose
outputs meet the error criterion for failure. At each
coordinate one can choose zero, one or two distinct unordered
pairs from the inputs with equal symbols within each pair.
Write \(L_i\) for the span of the selected differences,
using zero for an empty choice. Some nonzero subspace \(U\)
of the difference space of the inputs then satisfies
\begin{equation}\label{eq:ratecert}
       \sum_i\dim(U\cap L_i)\ge \eta\dim U+\omega .
\end{equation}
\end{lemma}

\begin{IEEEproof}
Let \(E\) be the difference space, \(r=\dim E\), \(t=m+1-r\)
and suppose the reverse strict inequality
holds for every choice and every nonzero \(U\le E\).
Write \(e_i\) for the number of missed words at coordinate
\(i\). Take \(a_i=(2-e_i)_+\) different equal-answer pairs.
They exist since \(s-e_i\) words take at most \(m\) listed
values. Set \(D=\sum_i a_i\) and let \(F\) count the
coordinates with \(a_i=2\). Then
\begin{equation}\label{eq:DF}
 D\ge (2-s\rho)b,\qquad F\ge(1-s\rho)b.
\end{equation}
Apply Lemma~\ref{lem:short} on the latter coordinates.
For each \(i\) we have \(a_i\le2\dim L_i\) and
\(a_i\le\dim L_i+\dim(H\cap L_i)\). Thus
\begin{align}
 D&<\eta\min\{2r,r+2t\}+2\omega\nonumber\\
  &\le\eta g+2\omega\le bR_*g, \label{eq:Dg}\\
 F&<\eta\min\{r,(r+2t)/2\}+\omega . \label{eq:Fweak}
\end{align}
Here we used the strict inequality on \(E\), and on \(H\)
when \(H\ne0\). The first minimum is at most \(4(m+1)/3\)
by a weighted average of its arguments and is integral.
The last bound on \(D\) uses \(g\ge2h\).

In fact \(F<bR_*h=\eta h+\omega\). This follows immediately
if \(\eta=0\). Otherwise a violation and \eqref{eq:Fweak} force
\[
       2h-(m+1)<t<(m+1)-h.
\]
For \(m+1=3u\) or \(3u+2\) no integer lies in this interval.
For \(m+1=3u+1\) it forces \(t=u\) and \(r=2u+1\). Choose
a hyperplane of \(E\) containing \(H\), possible since
\(\dim H\le2u\). All \(F\) selected spaces on the full
coordinates meet it nontrivially, by containment or dimension
two. The hyperplane has dimension \(2u=h\), giving
\(F<\eta h+\omega\), a contradiction.

For ordinary list recovery when \(m=3\) we additionally have
\begin{equation}\label{eq:exception}
                        (1-4\rho)b<2bR_* .
\end{equation}
If some four of the five inputs are affinely dependent, their
difference space has dimension at most two. At least
\((1-4\rho)b\) coordinates cover all four, so at each there
is a colliding pair among them. Select these pairs alone and
apply strictness on their four-point difference space.
If every four are affinely independent, the two differences
at each full coordinate are independent. Thus
\(D=\sum_i\dim L_i<\eta r+\omega\le4bR_*\). Now
\((2-5\rho)b\le D\) implies \eqref{eq:exception}.

Combining \eqref{eq:DF}, \eqref{eq:Dg}, \(F<bR_*h\)
and the extra inequality when applicable contradicts the
positive term attaining \(R_*\).
\end{IEEEproof}

\section{The Geometry of Three Collisions}\label{sec:three}

We turn to \(L=m+2\) and \(s=L+1\). At each coordinate a
full set of \(s\) covered words now requires three collisions.
Two subspaces will replace the single space in
Lemma~\ref{lem:short}.

For a set \(A\) of \(s\) distinct points let \(E\) be its
difference space, \(r=\dim E\), and \(t=L-r\). For a line
\(D\le E\), define the loss in the quotient by
\[
             w(D)=s-\card{A\bmod D}.
\]
Here a line means a one-dimensional linear space. Put
\[
 X=\sum_{w(D)\ge3} D,\qquad Y=\sum_{w(D)\ge2}D.
\]
Write \(x=\dim X\) and \(y=\dim Y\).

\begin{lemma}[Many collisions on lines]\phantomsection\label{lem:loss}
Over every finite field,
\begin{equation}\label{eq:xy}
                      x+y\le2t .
\end{equation}
If equality holds, consider any forest on \(A\) and let
\(W\) be the span of its edge differences. If the edge
differences are dependent then \(W\cap Y\ne0\).
\end{lemma}

\begin{IEEEproof}
Choose independent lines \(D_1,\ldots,D_y\), starting with
a basis of lines of loss at least three spanning \(X\)
and extending it by lines of loss at least two spanning \(Y\).
Join points whose difference lies in any of the chosen
lines. Write \(A_j\) for the resulting connected components,
including isolated points. Let \(I_j\) be the indices of
the lines used by edges of that component. Its difference
space is exactly \(\sum_{i\in I_j}D_i\), by connectivity
and the definition of \(I_j\). Define
\[
 t_j=\card{A_j}-1-\card{I_j},\quad
 c_i=\card{\{j:i\in I_j\}},\quad B=\sum_i(c_i-1).
\]
If there are \(v\) components, \(r\le y+v-1\), since
one representative per component suffices modulo \(Y\).
Consequently
\begin{equation}\label{eq:compcount}
                t\ge \sum_j t_j+B .
\end{equation}

Within \(A_j\), identify the directions indexed by \(I_j\)
with separate coordinate axes. For \(i\in I_j\) put
\(w_{ij}=\card{A_j}-\card{A_j\bmod D_i}\). We claim
\begin{equation}\label{eq:compress}
       \sum_{i\in I_j}\min\{2,w_{ij}-1\}\le 2t_j .
\end{equation}
Order the field with zero and one first. Compress each axis
in turn by replacing each nonempty fiber by the initial
segment of the same size on that axis. This preserves loss
on the chosen axis and cannot decrease loss on another.
Indeed, in a slice varying just those two coordinates,
the number of different values along the compressed axis
becomes the largest fiber size, at most the previous
number of such values. This is the contribution to the
projection dropping the other coordinate. Earlier compressions
are preserved because nested sets have nested initial segments.

The resulting set is downward closed in the product order.
It contains zero and every unit vector on its active axes,
as their losses are positive. The number of points beyond
these is \(t_j\). Loss along an axis counts the points with
nonzero entry there. After excluding the unit vector, count
at most two further points for that axis. These can be chosen
with support size at most two. Indeed, a point of larger
support containing the axis supplies two distinct such
points by coordinatewise decrease. Each extra point is
therefore counted at most twice. This proves \eqref{eq:compress}.

The endpoints of each pair on a selected line lie in the
same component. Hence
\(w(D_i)=\sum_{j:i\in I_j}w_{ij}\). Using \eqref{eq:compress},
\begin{align*}
 x+y&=\sum_i\min\{2,w(D_i)-1\}\\
     &\le B+\sum_j\sum_{i\in I_j}\min\{2,w_{ij}-1\}\\
     &\le B+2\sum_j t_j\le 2t-B .
\end{align*}
Equality in \eqref{eq:xy} forces \(B=0\) and \(r=y+v-1\).
Thus the difference spaces of the components have direct
sum \(Y\), and the component representatives project to
affinely independent points modulo \(Y\).

Suppose \(W\cap Y=0\) for a forest as in the statement.
Project its edges to the components. There are no loops.
If the resulting multigraph has a cycle, including a pair
of parallel edges, orient it cyclically. The sum of the
lifted edge differences belongs to \(W\cap Y\), so it
vanishes. At each visited component the incoming and outgoing
endpoints have difference in that component's own difference
space. Directness forces the endpoints to coincide in each
component. This gives a cycle in the original forest, which
is impossible. Thus the projected graph is a forest on
affinely independent points. Its edge differences are
independent by deleting leaves. So were the original ones.
\end{IEEEproof}

\subsection{A rank bound for at least three input symbols}

For \(s\) words witnessing failure, let \(e_i\) count the
missed words at coordinate \(i\). Select
\(a_i=(3-e_i)_+\) equal-answer pairs forming a forest on the
covered words. This is possible by taking spanning trees of
their equal-answer classes and retaining the required number
of edges. Write \(L_i\subseteq K_i\) for the span of their
differences, \(l_i=\dim L_i\), and
\[
         d_i(U)=\dim(U\cap L_i),\qquad d(U)=\sum_i d_i(U).
\]
We use the two necessary inequalities
\begin{align}
 A_0&=\sum_i a_i \ \ge\ (3-s\rho)b,\nonumber\\
 A_1&=\sum_i(a_i-1)_+ \ \ge\ (2-s\rho)b .\label{eq:savings}
\end{align}
When \(l_i=1\) the line \(L_i\) has loss at least \(a_i\)
because the chosen pairs are a forest.

\begin{lemma}[Three-collision certificate]\phantomsection\label{lem:threecert}
Suppose \(m\ge3\), \(L=m+2\), \(k=\lfloor L/2\rfloor\),
and \(R_*>0\) is the rate in \eqref{eq:twoextra}.
Fix \(0\le\eta\le bR_*\) and \(\omega=k(bR_*-\eta)\).
Then every failure gives a nonzero \(U\le E\) with
\(d(U)\ge\eta\dim U+\omega\).
\end{lemma}

\begin{IEEEproof}
Assume the opposite. Checking \(l_i=0,1,2,3\) gives
\begin{align*}
 2a_i&\le 3l_i+d_i(Y)+2d_i(X),\\
 (a_i-1)_+&\le l_i+d_i(X).
\end{align*}
Only \(l_i=1\) uses the loss observation. On summing and
using \eqref{eq:xy}, \(x\le t\), we get
\begin{align}
 A_0&<\eta(3r+y+2x)/2+3\omega\nonumber\\
    &\le\eta(3L-t+x)/2+3\omega,\nonumber\\
 A_1&<\eta(L-t+x)+2\omega .\label{eq:weak3}
\end{align}
The strict inequalities use \(E\ne0\). A zero \(X\) or
\(Y\) has zero contribution.

Write \(g'=\lfloor3L/2\rfloor\). We claim
\[
       A_0<\eta g'+3\omega,\qquad
       A_1<2\eta k+2\omega .
\]
This follows from \eqref{eq:weak3} for even \(L\), or when
\(x<t\). For odd \(L=2k+1\) and \(x=t\), \eqref{eq:xy}
forces \(X=Y\) of dimension \(t\), and the equality case
of Lemma~\ref{lem:loss} applies. Hence
\(a_i\le l_i+2d_i(X)\), since \(a_i>l_i\) forces the forest
to have dependent differences. We also have \(a_i\le3l_i\).
Consequently
\[
 A_0<\eta\min\{L+t,3r\}+3\omega,\qquad A_1\le 2A_0/3 .
\]
If \(t\le k-1\) or \(t\ge k+1\), the minimum is at most
\(3k\), giving both claims. At \(t=k\) the minimum is
\(3k+1=g'\), and \(X\) is a hyperplane of \(E\). Whenever
\(a_i\ge2\), \(L_i\) meets \(X\) nontrivially, either by
dimension or because \(l_i=1\) and \(Y=X\).
Thus \(A_1\le2d(X)<2\eta k+2\omega\).

Since \(g'\ge3k\), the claims give \(A_0<bR_*g'\)
and \(A_1<2bR_*k\), contradicting \eqref{eq:savings} and
\eqref{eq:twoextra}.
\end{IEEEproof}

\section{Forcing Three Collisions}\label{sec:forcing}

Here \(m\ge3\), \(L=m+2\), \(s=L+1\), and
\(k=\lfloor L/2\rfloor\). We prove the converse to
\eqref{eq:twoextra} for ordinary list recovery. This also
gives the converse for average-radius list recovery.

\subsection{Conventions for the constructions}

Suppose the rate exceeds the proposed bound by a fixed
positive amount along a sequence of growing lengths.
Choose a rational \(0\le\rho'\le\rho\) sufficiently close
to \(\rho\) that the bound at \(\rho'\) is still below the
rates by a fixed amount. Continuity permits this choice,
including \(\rho'=0\) when \(\rho=0\). The same convention
will be used in Section~\ref{sec:fivewords}.

Write \(B\) for a length on which all the prescribed
rational proportions give integral counts. We can require
\(B\) to be a multiple of any fixed integer needed for
equal divisions. For arbitrary \(b\), use the largest such
\(B\le b\) and restrict all input vectors to the common
kernel of the remaining \(b-B=O(1)\) coordinates. Call
the remaining input dimension \(n'\). These discarded
coordinates can be served exactly, and
\(n'\ge n-d(b-B)\). Thus a prescription at rate \(R\)
strictly below the original rates has
\begin{equation}\label{eq:slack}
              n'-dRB\ \ge\ \epsilon dB
\end{equation}
for some fixed \(\epsilon>0\) and large \(B\).

A variable required to vanish at \(RB\) or fewer coordinates
can be chosen in a space of dimension at least \(\epsilon dB\).
Any fixed number of such variables with separate constraints
can therefore be chosen independent of one another. Formal
points with distinct coefficient vectors then give distinct
inputs. When constraints on different variables are coupled,
we justify distinctness separately. Positions allowing any
\(j\) omissions can be divided equally among cyclic strings
of \(j\) consecutive words. Equal omission counts in these
descriptions use only fixed denominators.

\subsection{Even output size}

If \(L=2k\), then \(k\ge3\) and \(s=2k+1\).
Put \(R=(3-s\rho')_+/(3k)\), \(K=RB\). Use the \(s\) points
\[
      0,\quad v_j,\quad v_j+v_{j+1}\qquad(1\le j\le k),
\]
with cyclic subscripts. Assign each \(v_j\) a disjoint group
of \(K\) coordinates where it must vanish. In its group
there are three disjoint equal-answer pairs. One pairs
zero with \(v_j\), and the other two pair each neighbor
with its sum with \(v_j\). Hence every assigned position
covers all \(s\) points. On the remaining \(B-kK\) positions
omit three words each, balanced over all words. The total
is \(3(B-kK)\le s\rho'B\).

\subsection{Odd output size and a chain of squares}

Suppose \(L=2k+1\). Put \(R\) equal to the value in
\eqref{eq:twoextra} at \(\rho'\) and set \(K=RB\).
Use the integers
\[
  J=\min\{K,B-kK\},\quad
  W=K-J,\quad Z=B-kK-J .
\]
Here \(0\le R\le1/k\). We will serve all words at
\((k-1)K+W\) positions, omit a single word at \(2J\)
positions and omit three at each of the remaining \(Z\).
The total number omitted is
\begin{equation}\label{eq:pathcount}
  2J+3Z=\max\{2B-2kK,\,3B-(3k+1)K\}\le s\rho' B.
\end{equation}

First let \(k\ge3\). Use formal variables
\(v_1,\ldots,v_{k+1}\), partial sums \(p_0=0\),
\(p_j=\sum_{i=1}^j v_i\), and \(q_j=p_{j-1}+v_{j+1}\)
for \(1\le j\le k\). These \(k+2+k=s\) words form a
chain of \(k\) parallelograms
\[
           P_j=\{p_{j-1},p_j,q_j,p_{j+1}\}.
\]
Successive parallelograms share an edge. For \(2\le j\le k\)
vanishing of \(v_j\) supplies three disjoint pairs.
Indeed \(P_{j-1}\) and \(P_j\) each give two pairs with
one common pair. Assign each interior variable a disjoint
group of \(K\) positions. Give the two end variables
\(v_1,v_{k+1}\) groups of size \(K\) each, disjoint from
the interior groups and overlapping one another in \(W\)
positions. Each end gives two disjoint pairs on its own
parallelogram, so on its \(J\) unshared positions we may
omit any one word outside that parallelogram. In the
overlap, the two end parallelograms have at most one common
vertex, giving at least three losses.

For \(k\ge4\), \(P_1,P_k\) are disjoint. Partition the \(s\)
words into two equal sets so the first excludes \(P_1\)
and the second excludes \(P_k\). This is possible since
\(s/2=k+1\ge4\). Balance the \(J\) single omissions of each
end over its assigned set. Balance the \(3Z\) other omissions
over all words. By \eqref{eq:pathcount} this gives the
required error bound on every word.

For \(k=3\), \(P_1,P_3\) have one common point \(p_2\).
Use all four words of \(P_3\) equally for omissions at
the left end, and its complement equally at the right end.
To omit \(p_2\) on the left we need a different direction.
Use \(v_1+v_3\) in place of \(v_1\) just on these positions.
Its two pairs are
\[
                \{p_0,q_2\},\qquad\{q_1,p_3\}.
\]
Neither contains \(p_2\). Figure~\ref{fig:chain} shows
this change. The overlap still uses \(v_1\).

\begin{figure}[!t]
\centering
\footnotesize
\setlength{\unitlength}{1pt}
\begin{picture}(188,146)
\thinlines
\put(30,30){\line(1,0){120}}
\put(30,30){\line(0,1){48}}
\put(30,78){\line(1,0){120}}
\put(90,30){\line(0,1){96}}
\put(150,30){\line(0,1){96}}
\put(90,126){\line(1,0){60}}
\put(60,54){\makebox(0,0){\(P_1\)}}
\put(120,54){\makebox(0,0){\(P_2\)}}
\put(120,110){\makebox(0,0){\(P_3\)}}
\linethickness{1pt}
\qbezier[34](30,30)(90,-11)(150,30)
\qbezier[34](30,78)(90,119)(150,78)
\multiput(30,30)(60,0){3}{\circle*{3}}
\multiput(30,78)(60,0){3}{\circle*{3}}
\multiput(90,126)(60,0){2}{\circle*{3}}
\put(90,78){\circle{8}}
\put(25,30){\makebox(0,0)[r]{\(p_0\)}}
\put(90,22){\makebox(0,0){\(p_1\)}}
\put(81,69){\makebox(0,0)[r]{\(p_2\)}}
\put(155,78){\makebox(0,0)[l]{\(p_3\)}}
\put(150,135){\makebox(0,0){\(p_4\)}}
\put(25,78){\makebox(0,0)[r]{\(q_1\)}}
\put(155,30){\makebox(0,0)[l]{\(q_2\)}}
\put(90,135){\makebox(0,0){\(q_3\)}}
\end{picture}
\caption{The eight formal points for \(k=3\). The horizontal
edges of \(P_1\) give two pairs with difference \(v_1\).
The dotted pairs use \(v_1+v_3\) and both avoid the shared
point \(p_2\). The drawing records incidences only.}
\label{fig:chain}
\end{figure}

To meet the coupled constraints, choose the entire left
group of \(K\) positions to minimize the rank deficiency
\(\Delta\) of Section~\ref{sec:rate}, computed on the
restricted source. Write \(\delta\) for this minimum.
Choose the other groups with the stated sizes and overlap.
The independent constraints on \(v_3\) leave dimension at
least \(n'-dK+\delta\), since its group has size \(K\).
The prescribed image of \(v_1\) on the left is either zero
or the negative of the image of \(v_3\) at each position.
Its compatibility costs at most \(\delta\) dimensions
of \(v_3\). Choose \(v_3\ne0\) after imposing compatibility
and choose \(v_1\) in its solution coset of dimension at
least \(n'-dK\), outside the span of \(v_3\). Choose
\(v_2,v_4\) independently of their span in succession.
The slack in \eqref{eq:slack} permits these choices.

\subsection{The six-word case}

For \(k=2\) use the six points
\[
                 \{0,x,y\}+\{0,z\}.
\]
Reserve \(K\) positions where \(z\) must vanish and \(W\)
further positions where \(x,y\) must both vanish. Either
restriction gives at most three answers. Divide the next
\(2J\) positions equally among the three requirements
\[
                   x=0,\qquad y=0,\qquad x-y=0
\]
in the corresponding coordinates. Each identifies two
of the three representatives \(0,x,y\). Either word over
the remaining representative can be omitted. Thus the
\(2J\) single omissions can be shared equally by all six
words. The last \(Z\) positions are treated as before.

We justify simultaneous feasibility. Work in the common
kernel of the \(W\) positions, of dimension \(n_0\ge n'-dW\).
For any equal partition of the \(2J\) positions let \(S\)
be the solution space of pairs \((x,y)\) satisfying their
requirements. Put \(H=n_0-dJ\), so \(\dim S\ge2H\) and
\(H\ge n'-dK\). Write \(r_1,r_2,r_3\) for the dimensions
of the images of \(S\) under \(x,y,x-y\), respectively.
Any two determine the pair, hence \(r_i+r_j\ge2H\)
for \(i\ne j\).

Some equal partition has all three ranks at least \(H-d\).
Otherwise every partition has exactly one rank below \(H-d\)
and the other two exceed \(H+d\). Swapping two positions
between parts changes any rank by at most \(2d\), since
the intersection of the old and new solution spaces has
codimension at most \(2d\) in each. The low index thus cannot
change in one swap. Equal partitions are connected by swaps,
but permuting the three parts permutes these ranks. Indeed
exchanging \(x,y\) and replacing \((x,y)\) by \((x,x-y)\)
generate the required permutations up to signs. This is a
contradiction.

On the chosen partition a uniform solution has probability
at most \(3p^{-(H-d)}\) of any of \(x,y,x-y\) vanishing
as a vector. This tends to zero by \eqref{eq:slack}.
Choose a solution avoiding these events and then choose
\(z\) in its prescribed kernel outside the span of \(x,y\).
The six words are distinct. This completes the converse
for \(m\ge3\).

\section{Two Input Symbols and Four Outputs}\label{sec:fivewords}

Here \(m=2\), \(L=4\), \(s=5\). The ordinary folded-code
formulas for these parameters, including their dependence
on the characteristic, are due to Schubr~\cite[Th.~1.9]{SchubrFive}.
His weighted five-point argument and coordinate constructions
motivate this section. We give the details needed for the
stronger quantifiers here. The converse allows arbitrary
additive codes, including codes whose coordinate maps have
large rank deficiencies. We also treat the entire average-radius
curve and scalar random coding.

\subsection{A five-point certificate}

Keep the notation of Section~\ref{sec:three}, including
the two totals in \eqref{eq:savings}, and use the
terms \(u,v,w,z\) from \eqref{eq:fivecap}.
The following argument works over a base field of any size.

\begin{lemma}\phantomsection\label{lem:fivecert}
Suppose \(R_*>0\) in \eqref{eq:fivecap} and
\(0\le\eta\le bR_*\). Every failure gives a choice of
at most three equal-answer pairs per coordinate and
a nonzero \(U\le E\) with \(d(U)\ge\eta\dim U+\omega\),
where \(\omega=bR_*-\eta\).
\end{lemma}

\begin{IEEEproof}
Assume strictness in the other direction for every choice.
We show that
\begin{equation}\label{eq:fivecost}
          A_0<5bR_*,\qquad A_1<3bR_* .
\end{equation}
Use the forests above, so the \(5-e_i\) covered words form
at most two connected classes when \(e_i\le2\).
In dimensions one and four these bounds are immediate.
Indeed for \(r=1\), \(a_i\le3l_i\) and
\((a_i-1)_+\le2l_i\). For \(r=4\) all five points are
affinely independent, so \(a_i=l_i\) and
\((a_i-1)_+\le2l_i/3\).

At \(r=3\) at most two distinct values in a quotient
require a kernel of dimension at least two on \(E\).
Thus \(l_i=1\) gives \(a_i\le2\), and \(A_1\le d(E)\).
Since \(t=1\), Lemma~\ref{lem:loss} gives \(y\le2\).
Take a plane \(P\le E\) containing \(Y\). We have
\(a_i\le l_i+d_i(P)\), since every two-space meets \(P\)
and any \(l_i=1\) with \(a_i=2\) lies in \(Y\).
Hence \(A_0\le d(E)+d(P)<5bR_*\).

At \(r=2\) there is at most one line of loss at least three.
Two different such quotients would embed the five points
in a product of size at most four. Hence \(x\le1\).
Use \(a_i\le 2l_i+d_i(X)\) and
\((a_i-1)_+\le l_i+d_i(X)\). This proves \eqref{eq:fivecost}
in all dimensions, since \(\eta n+\omega\le bR_*n\)
for \(n\ge1\). In particular \(u,v<R_*\), proving the
average-radius assertion by contradiction.

For ordinary recovery we show additionally that \(w<R_*\)
in characteristic two, and \(\min(w,z)<R_*\) in odd
characteristic. Three collinear points immediately give
\(z<R_*\), since at least \((1-3\rho)b\) coordinates
cover all three, requiring a collision along their common
line. Select one such pair there. We can therefore set aside
collinear triples in odd characteristic.

Whenever \(A_0<(9/2)bR_*\), we have
\(6-11\rho\le2(3-5\rho)<9R_*\), as desired.
This applies for \(r=1,4\), for \(r=2\) without a line
of loss three or more, and for \(r=3\) when every four
points are affinely independent. In the last case any two
different edge differences are independent, giving
\(2a_i\le3l_i\). If \(r=3\) with a collinear triple of
direction \(D\), then \(a_i\le l_i+d_i(D)\).
Indeed a full coordinate identifies two of the triple.
Two dependent edges witnessing \(a_i=2\) give the unique
affine relation up to scale, supported on the triple.
Both cases put \(D\) in \(L_i\). Thus \(A_0<4bR_*\).

Two cases remain. Mark one of the five words. At coordinate
\(i\) let \(c_i\) count the missed unmarked words and
\(e_i'\) indicate a miss of the marked one. We will have
\begin{equation}\label{eq:mark}
        6\le3(l_i+d_i(H))+2c_i+3e_i'
\end{equation}
for a space \(H\) with \(r+\dim H\le3\).
This gives \(6b<9bR_*+11\rho b\) by summation.

For \(r=3\) with four coplanar points and no collinear
triple, mark the remaining point and use \(H=0\).
If \(l_i=1\) and four points are covered, the two pairs
must be disjoint, and their difference relation is supported
on the four coplanar points. Thus the missed word is marked.
Five cannot be covered with \(l_i=1\). These facts imply
\eqref{eq:mark}, since with \(l_i=0\) at least three
are missed, and \(l_i\ge2\) already suffices.

Finally take \(r=2\) in characteristic two with a line
\(H\) of loss at least three. The points lie on two
parallel lines of sizes four and one or three and two.
For \(l_i=1,\ L_i\ne H\) a colliding pair must cross the
two lines. In the first split two such disjoint pairs are
impossible, so any mark suffices. In the second split,
two disjoint pairs crossing the lines in a common direction
force the difference of the two selected points on the
longer line to equal the difference on the shorter line,
up to sign. Indeed translate the two crossing vectors to
a common origin and project modulo \(H\). They are parallel
and have the same nonzero projection, hence are equal.
In characteristic two the three unordered differences on
the longer line are distinct with no sign ambiguity.
Thus at most one pair on that line can occur. Mark the
third point, or any point if no pair qualifies.
A single omission when \(l_i=1,\ L_i\ne H\) must now omit
the mark. This proves \eqref{eq:mark} and the lemma.
\end{IEEEproof}

\subsection{Converse schedules}

Use the convention of Section~\ref{sec:forcing}. The following
schedules describe fractions of the active coordinates.
To combine two schedules on the same formal points, split
the positions in the given proportions. For a variable
that must vanish in certain positions, its total normalized
load is the fraction of positions with this requirement.
When each load is at most \(R\), the slack in
\eqref{eq:slack} allows independent choices. All error
bounds between the listed corner points follow by rational
interpolation, and the largest radius covers any larger one.

Take the five points
\[
                      0,x,y,x+y,z_0 .
\]
Here \(z_0\) is a vector, distinct from the scalar \(z\)
above. Vanishing of any two variables makes every word
fit. Vanishing of \(x\) or \(y\) alone lets the four
parallelogram vertices fit, with \(z_0\) omitted.

At zero error assign a third of the positions to each
pair of variables vanishing, for load \(2/3\).
At radius \(3/5\), use no constraints and omit three
words per position in balance, for load zero.

For the average criterion insert the corner
\((\rho',R)=(1/10,1/2)\). In equal quarters set the following
variables to zero,
\[
               \{x,z_0\},\qquad\{y,z_0\},\qquad\{x\},\qquad\{y\}.
\]
The mean fraction of errors is \(1/10\).
These three corners give \(\max(0,u,v)\).

For the ordinary criterion use instead the intermediate
corner \((3/10,3/10)\). Use fractions \(3/20\) each for
the same four choices, leaving \(2/5\) unconstrained.
On those positions retain \(z_0\) and one parallelogram
vertex in rotation. Each word misses a fraction \(3/10\).
This gives \(\max(0,u,w)\), including the entire required
curve in characteristic two.

In odd characteristic a second schedule uses
\[
                      0,x,2x,y,x+y .
\]
For \(0\le\rho'\le1/5\) impose \(x=0\) at a fraction
\(1-3\rho'\) of the positions, \(y=0\) at a fraction
\(\rho'\), and \(y=x\) at a fraction \(\rho'\).
The equalities here refer to coordinate images. The first
positions cover all five. On the next two parts omit \(2x\)
and zero respectively. In the remaining fraction \(\rho'\)
retain just zero and \(2x\). Each word misses a fraction
\(\rho'\). After \(1/5\) interpolate this corner with the
unconstrained schedule at \(3/5\), on these same five points.
The required load is \(\max(0,u,z)\).

To see that the coupled equations for \(y\) cause no extra
cost, their combined group has size at most that of the
group for \(x=0\), also after interpolation. Give the
combined group minimum rank deficiency among sets of its
size. As in Section~\ref{sec:rate}, the available dimension
for \(x\) exceeds the compatibility cost by at least the
slack in \eqref{eq:slack}. Choose \(x\ne0\), then \(y\)
in its solution coset outside the span of \(x\). All five
inputs are distinct in odd characteristic. Taking the better
of the two schedules gives \(\max\{0,u,\min(w,z)\}\).
This proves the remaining converse.

\section{Attaining the Rates}\label{sec:attain}

For either output size and either error criterion,
Lemmas~\ref{lem:ratecert}, \ref{lem:threecert} and
\ref{lem:fivecert} give the following common statement.
If \(R_*>0\) and \(s\) distinct inputs witness failure,
fix \(0\le\eta\le bR_*\) and put
\(\omega=\kappa(bR_*-\eta)\). At each coordinate we can
select at most \(s-m\) distinct equal-answer pairs, with
difference spans \(L_i\subseteq K_i\), so that for some
nonzero \(U\) in the difference space of the inputs
\begin{equation}\label{eq:generalcert}
          \sum_i\dim(U\cap L_i)\ge\eta\dim U+\omega .
\end{equation}
In particular, taking \(\eta=bR_*\), a sufficient condition
for the chosen list bound is
\begin{equation}\label{eq:strong}
 \sum_i\dim(U\cap K_i)<bR_*\dim U
             \quad(0<\dim U\le L).
\end{equation}
The smaller difference spans in \eqref{eq:generalcert}
make the following count independent of the alphabet in
its choice of collision patterns.

\subsection{Random linear codes}

Take \(R_*>0\) and choose the maps \(\pi_i\) independently
and uniformly. Translate a putative bad set so that its first
point is zero, translating the lists accordingly. Identify
its difference space with \(\mathbb F^r\).
For each \(1\le r\le s-1\) there are at most \(p^{r(s-1)}\)
ordered point configurations in this model space and at most
\(p^{r^2}\) choices of \(U\), by specifying spanning vectors.
There are at most \(J^b\) choices of the pairs.
For \(n\le dbR_*\) use \(\eta=n/d\) and retain only choices
satisfying \eqref{eq:generalcert} with \(a=\dim U>0\).

It suffices to count injections on \(U\), since any actual
bad set gives one. For each of at most \(p^{na}\)
linear injections \(f:U\to\mathbb F^n\), the probability
that all \(f(U\cap L_i)\) lie in the respective kernels is
\[
         p^{-d\sum_i\dim(U\cap L_i)}\le p^{-na-d\omega}.
\]
The factor \(p^{na}\) cancels exactly. A union bound gives
probability at most
\begin{equation}\label{eq:random}
               s\,p^{2s^2} J^b p^{-\kappa(dbR_*-n)}
\end{equation}
of any bad input set. Noninjectivity of the encoder has
probability at most \(p^{n-db}\), by a union bound over
nonzero vectors. Take
\[
 n=\left\lfloor dbR_*-\frac{b\log_p J+2s^2+\log_p s+1}{\kappa}
                                                     \right\rfloor .
\]
If \(n>0\) the two failure bounds sum to less than one
since \(R_*\le2/3\) and the rounding term is positive. Otherwise a zero rate suffices.
Division by \(bd\) gives \eqref{eq:ratedown}. The same
calculation with fixed positive rate slack proves the
probability assertion, completing Theorem~\ref{thm:rates}.

\subsection{Explicit folded Reed--Solomon codes}

The certificate also gives a direct application of the
folded evaluation argument for strong subspace designs
in~\cite{GK}. Suppose \(R_*>0\), \(d\ge L\), \(p-1\ge bd\),
and choose \(\gamma\in\mathbb F^*\) of order at least \(bd\).
For a polynomial \(f\) of degree below
\[
                    n=\lceil b(d-L+1) R_*\rceil
\]
the \(i\)th packet consists of the \(d\) evaluations at
\(\gamma^{(i-1)d+j}\), \(0\le j<d\). This code has rate
at least \((1-(L-1)/d)R_*\) and satisfies the chosen condition.

Indeed, take a space \(U\) of polynomials of dimension
\(a\le L\), \(a>0\), and a basis \(f_1,\ldots,f_a\)
of distinct degrees. The polynomial
\[
     W(X)=\det\big(f_j(\gamma^k X)\big)_
                     {0\le k<a,\,1\le j\le a}
\]
is nonzero since its leading coefficient is a nonzero
multiple of a Vandermonde determinant on distinct powers
of \(\gamma\). Its degree is at most \(a(n-1)\).
For a packet \(i\), change the basis to start with a basis
of \(U\cap K_i\), multiplying \(W\) by a nonzero scalar.
At each of the first \(d-a+1\) evaluation points in that
packet, every entry of those initial columns vanishes.
Consequently each such point is a root of multiplicity at
least \(\dim(U\cap K_i)\). The packets are disjoint, giving
\[
   \sum_i\dim(U\cap K_i)\le\frac{a(n-1)}{d-a+1}
                           <baR_* .
\]
Use \eqref{eq:strong}. Take \(d\to\infty\) with \(b\to\infty\).
Choosing \(p\) to be the least power of two or of three
strictly above \(bd\) gives explicit sequences of both
characteristic types, with \(p\le3bd\). The required field
and element can be found by elementary search in time
polynomial in \(p\). This proves Theorem~\ref{thm:capacity}
together with the converses.

\subsection{Finding the list}

For completeness we specialize the linear interpolation
method of~\cite{GWang} to these parameters. Assume \(d\ge64m\)
and \(R_*>0\). We seek all messages with at most \(\rho b\)
errors, also when using the average-radius guarantee.
Put \(a=8m\), \(w=d-a+1\), and \(B=\lfloor bmw/(a+1)\rfloor\).
Find a nonzero polynomial
\[
        Q(X,Y_0,\ldots,Y_{a-1})
            =A(X)+\sum_{j=0}^{a-1} A_j(X)Y_j
\]
with \(\deg A\le B+n-1\) and \(\deg A_j\le B\).
For each symbol in each input list impose a zero of \(Q\)
at each of its \(w\) consecutive windows of length \(a\),
using for \(X\) the first evaluation point of that window.
There are at most \(bmw\) homogeneous linear conditions and
\((a+1)B+n+a>bmw\) coefficients.

For a message \(f\) meeting the error bound,
\[
       A(X)+\sum_{j=0}^{a-1} A_j(X) f(\gamma^j X)
\]
has at least \((1-\rho)bw\) distinct roots. Its degree is
smaller, since
\[
 \frac{B+n-1}{bw}
       < \frac{m}{a+1}+\frac{d-L+1}{w}R_*<1-\rho .
\]
For the last inequality use \((d-L+1)/w\le8/7\),
\(m/(a+1)<1/8\), and \(R_*+\rho\le2/3\) throughout the
range \(R_*>0\), directly from the rate formulas. The polynomial
therefore vanishes identically.

If every \(A_j\) is zero there can be no such message.
Otherwise the identity gives an affine linear system on
the coefficients of \(f\). Divide all \(A_j\) by their
common lowest power of \(X\) in its homogeneous part,
obtaining \(B_j\) with some \(B_j(0)\ne0\). If a nonzero
homogeneous solution has lowest exponent \(e\), then
\(\sum_j B_j(0)(\gamma^e)^j=0\). Since \(\gamma^e\)
are distinct for \(0\le e<n\), there are at most \(a-1\)
possible lowest exponents. By elimination the solution
space has dimension at most \(a-1\). Enumerate at most
\(p^{8m-1}\) candidates and check the original lists.
When \(R_*\le1/2\) and \(R_*+\rho\le1/2\), the
same proof works with \(a=4m\) and \(d\ge16m\), using
\((d-L+1)/w\le4/3\). Both choices take polynomial time
in \(b,d\) for fixed \(m\)
with the above choice \(p\le3bd\). The bound concerns
the explicit folded family.

\subsection{A finite separation without radius rounding}

Consider \(m=3,\ L=4,\ \rho=1/15,\ b=15,\ p=521,\ d=34\).
The element \(\gamma=3\) has order 520, as can be checked
by raising it to \(520/\ell\) for
\(\ell\in\{2,5,13\}\). Take all polynomials of degree below
\(n=171\). The preceding rank bound gives
\[
      \frac{n-1}{d-4+1}=\frac{170}{31}
                     <\frac{11}{2}=b\Rord .
\]
Thus no lists of size three can have five codewords each
with at most one error.

Partition the 510 evaluation points into consecutive groups
of 170. For each group take the monic polynomial whose
roots are its points, denoting the three polynomials in
order by \(X_1,X_2,X_3\). Consider the five messages
\[
             0,\quad X_1,\quad X_2,\quad X_1+X_2,\quad X_3 .
\]
They are distinct, as seen by restricting to the first two
groups. On each of the first ten packets all five messages
take at most three different packet values, since one of
\(X_1,X_2\) vanishes. List those values. On each of the
last five packets list the values of \(0,X_1,X_2\).
These cover \(X_3\) as well. The total error count is at
most five, which violates the average-radius requirement.
Both error budgets are integers. This example only uses
the list bound, whose proof needs \(d\ge L\). The algorithmic
condition \(d\ge64m\) is separate.

\section{Exact Attainment over Packet Alphabets}\label{sec:strict}

The folded construction incurs a rate loss of order \(1/d\)
for fixed \(m\). We give an alternative existence proof that
achieves a rational rate \(R_*>0\) exactly for fixed \(b\)
over suitable packet alphabets. This is attainment of the
limiting rate, with no assertion of optimality for that
particular \(b\). The strict inequalities obtained here
will also be needed for the two-packet problem.

\begin{lemma}[Strict intersection bound]\phantomsection\label{lem:strict}
Fix a prime \(P\), integers \(b,M\ge1\), and a rational number
\(0<\lambda<b\). For all sufficiently large \(d\) such that
\(n=\lambda d\) is integral there are linear maps from
\(\F_P^n\) to \(\F_P^d\) whose kernels satisfy
\begin{equation}\label{eq:strict}
  \sum_i\dim_{\F_P}(U\cap K_i)<\lambda\dim_{\F_P} U
    \quad(0<\dim_{\F_P} U\le M).
\end{equation}
The joint map is injective. The inequality holds for every
subfamily with the same right side and after arbitrary
direct sums of systems with the same parameters \(b,M,\lambda\).
\end{lemma}

\begin{IEEEproof}
Write \(\lambda=A/B\) in lowest positive integer terms.
Use \(\K=\F_q\), \(q=P^p\), and let \(D\ge M^2+3\).
Choose independent uniform \(\K\)-linear maps from
\(\K^{AD}\) to \(\K^{BD}\), and view them over \(\F_P\).
Thus \(n=pAD,\ d=pBD\). We show existence for all
sufficiently large \(p\), uniformly in \(D\) in this range.

A violation supplies a prime-field space \(E=\F_P^s\),
\(1\le s\le M\), subspaces \(E_i\le E\) with
\(\sum_i\dim_{\F_P} E_i\ge\lambda s\), and a prime-field
linear injection \(f:E\to\K^{AD}\) carrying \(E_i\) into
\(K_i\). Fix \(E,(E_i)\) before drawing the maps.
There are at most \(M P^{bM^2}\) choices, by specifying
spanning matrices.

Extend the fixed spaces to \(\K\) and denote them by
\(\widetilde E,\widetilde E_i\). Write \(l=\dim_\K\).
Choose a nonzero \(W\le\widetilde E\) of smallest dimension
\(w\) satisfying
\[
    B\sum_i l(W_i)\ge A w,\qquad W_i=W\cap\widetilde E_i .
\]
Such a space exists by taking \(\widetilde E\) as a candidate.
Every proper nonzero \(H<W\) has
\(B\sum_i l(H\cap W_i)<A l(H)\).

The \(\K\)-linear extension of \(f\) need not be injective.
It must, however, be nonzero on at least one Frobenius
conjugate of \(W\). Indeed the span of all the conjugates
is nonzero and invariant under coordinatewise \(P\)th
powers. Its unique reduced row echelon basis therefore
has entries in \(\F_P\). Vanishing on that span would
contradict injectivity on \(E\). At most \(s\) fixed
conjugates suffice to span it, and each has the same
minimality property since the \(\widetilde E_i\) are
defined over \(\F_P\).

For any one such \(W\), count nonzero \(\K\)-linear maps
\(Z:W\to\K^{AD}\) taking each \(W_i\) into \(K_i\).
Full-rank maps number at most \(q^{ADw}\). Each works with
probability \(q^{-BD\sum_i l(W_i)}\), by independence and
uniformity of the coordinate maps. Their expected number is
at most one. A map of rank \(j\) with \(0<j<w\) has
kernel \(H\) satisfying
\begin{align*}
 B\sum_i l(ZW_i)&=B\sum_i[l(W_i)-l(H\cap W_i)]\\
               &\ge Aw-A(w-j)+1=Aj+1.
\end{align*}
There are at most \(q^{M^2}\) choices of \(H\), and at
most \(q^{ADj}\) maps for each. Thus the expected number
of nonzero maps is at most \(1+M q^{M^2-D}\).
Whenever any exists, at least \(q-1\) exist by scalar
multiplication. A union bound over the fixed choices gives
failure probability at most
\[
        M^2 P^{bM^2}\frac{1+M q^{M^2-D}}{q-1},
\]
which tends to zero. The scalar multiples handle the case
of equality in the dimension count while the Frobenius
argument still excludes prime-field witnesses.

A nonzero vector in the joint kernel would violate
\eqref{eq:strict} on a line. Removing labels can only
decrease its left side. To prove stability under direct
sums, filter \(U\) by setting successive initial blocks to
zero. Project each term onto its first remaining block,
obtaining spaces \(U_j\) whose dimensions sum to \(\dim U\).
The analogous projected spaces for \(U\cap K_i\) are
contained in \(U_j\cap K_{ij}\), where \(K_{ij}\) is the
kernel in block \(j\). Add the bounds for all nonzero
\(U_j\). At least one is nonzero, so strictness persists.

Finally we have packet sizes \(d=BpD\) with \(p,D\)
independently sufficiently large. In particular \(d/B\)
can take two coprime values \(a^2,(a+1)^2\) for large \(a\).
Every sufficiently large integer is a nonnegative integer
combination of these, by choosing the coefficient of the
second to give the desired residue modulo the first. This
proves the claimed range of \(d\).
\end{IEEEproof}

\begin{corollary}\phantomsection\label{cor:rational}
Fix \(b,m,L,\rho\), either list-recovery criterion and a prime
\(P\). For any rational \(0<R\le R_*\), all sufficiently
large \(d\) with \(Rbd\) integral admit an additive code
of rate \(R\) over an alphabet of size \(P^d\) meeting that
criterion. Taking direct sums of these encoders preserves
the guarantee at the same input and output list sizes.
\end{corollary}

\begin{IEEEproof}
Use Lemma~\ref{lem:strict} with \(M=L,\ \lambda=bR\),
and apply \eqref{eq:strong} over the prime field. Arbitrary
lists in the product alphabet are allowed after taking a
direct sum.
\end{IEEEproof}

\section{Five Coordinates and a Larger Alphabet}\label{sec:fixed}

The distinction in \eqref{eq:fivecap} persists at a fixed
length of five, with different rates because the length is
now held fixed. Let \(M(q)\) be the largest size of an
additive code over \(\F_q\) with five coordinates, input
lists of size two, output cap four and at most one error
per word. We prove Theorem~\ref{thm:fixed}.

\subsection{Odd characteristic}

Write \(q=P^d\) for an odd prime \(P\). Suppose an additive
encoder has input dimension \(n>2d\) over \(\F_P\).
Use the five points \(0,x,2x,y,x+y\) of
Section~\ref{sec:fivewords}. Choose two positions \(T\)
of minimum rank deficiency \(\delta\) and two other
positions \(G\). On \(G\) require \(x\) to vanish. On
\(T\) require the image of \(y\) to vanish in one position
and to equal the image of \(x\) in the other. Compatibility
costs at most \(\delta\) dimensions, leaving at least
\(n-2d>0\) for \(x\). Choose \(x\ne0\). The solution coset
for \(y\) has dimension at least one. If some solution is
outside the line of \(x\), we obtain five distinct inputs
and the schedule at \(\rho=1/5\) gives at most one omission
per word. If the whole coset lies on that line, it is the
line, so \(x\) vanishes on \(T\) as well. In this case
take any \(y\) outside the line. All five inputs fit on the
four positions in \(G\cup T\), which already suffices.
This proves \(M(q)\le q^2\).

For attainment take scalar coordinates \(y,x,x+y,x+ay,x+cy\)
with distinct slopes. If each of five inputs has at most
one error, at least 20 symbols are covered in total.
Covering \(j\) symbols at a position with two values requires
at least \(j-2\) colliding pairs, strictly more when \(j=5\).
No pair can collide twice. There are ten pairs, so every
position must cover exactly four symbols, split into two
equal pairs. Each input is missed just once. Number the
inputs from 0 to 4 by their missed positions in the indicated
coordinate order.

The table lists all possibilities. An entry \(ij,kl\)
means that \(i,j\) agree and \(k,l\) agree. To obtain the
rows, choose a pairing of the four available indices at
each step without reusing a pair. Put
\[
   B_1=a^2-3a+1,\quad B_2=a^2+a-1,\quad B_3=a^2-a-1 .
\]
The last column gives the determinant up to sign after
translating input 0 to zero. Use the eight equations from
the first four positions on the variables \(x_1,\ldots,x_4\),
\(y_1,\ldots,y_4\). For example \(ij\) at slope \(a\)
contributes \(x_i-x_j+a(y_i-y_j)=0\).
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
\(y\)&\(x\)&\(x+y\)&\(x+ay\)&\(x+cy\)&Minor\\
\midrule
12,34&03,24&04,13&02,14&01,23&\(B_1\)\\
12,34&04,23&03,14&01,24&02,13&\(B_2\)\\
13,24&02,34&03,14&04,12&01,23&\(B_1\)\\
13,24&04,23&01,34&02,14&03,12&\(B_3\)\\
14,23&02,34&04,13&01,24&03,12&\(B_3\)\\
14,23&03,24&01,34&04,12&02,13&\(B_2\)\\
\bottomrule
\end{tabular}
\end{center}
Avoiding zero, one and the roots of the three quadratics
excludes at most eight field elements. Choose \(a\) outside
this set, then \(c\notin\{0,1,a\}\). The eight equations
force all inputs to coincide, proving attainment for
\(q\ge9\).

\subsection{A dimension bound in characteristic two}

Let \(q=2^d,\ d\ge6\). We prove that an input dimension
\(n>7d/3\) forces failure. Any two kernels then meet in
dimension at least \(n-2d\ge3\). We seek independent binary
vectors \(x,y,z\) and the five points \(0,x,y,x+y,z\).
It suffices to cover all points at three positions and all
four parallelogram points at a fourth position. At the last
position include \(z\)'s answer. Every word then misses at
most one position.

If three kernels have a common nonzero vector, call them
\(K_1,K_2,K_3\) and take this vector for \(z\). Choose
\(x\in K_1\cap K_4\), \(y\in K_2\cap K_3\) successively
so that all three are independent. These choices suffice.
Otherwise solve the homogeneous conditions
\begin{equation}\label{eq:seven}
 \begin{aligned}
   x,z&\in K_1,&\quad x,y+z&\in K_2,\\
   y,z&\in K_3,& x+y&\in K_4 .
 \end{aligned}
\end{equation}
There is a nonzero solution since there are at most \(7d\)
scalar conditions on \(3n\) unknowns. An independent
solution gives the required lists.

For a dependent solution, the absence of a common vector
in three kernels rules out \(y=0\), \(x=y\), \(x=z\) and
\(x+y+z=0\). For example the last equality puts \(z\)
in \(K_1\cap K_3\cap K_4\), hence \(z=0\) and \(x=y\),
which by \eqref{eq:seven} forces zero. The other exclusions
follow by direct substitution. The remaining cases give
a plane in one kernel whose three nonzero vectors belong
to the other three kernels in \eqref{eq:seven}.
\begin{center}
\begin{tabular}{ccc}
\toprule
Case & Containing kernel & Nonzero vectors\\
\midrule
\(x=0\)&\(K_3\)&\(z,y+z,y\)\\
\(z=0\)&\(K_2\)&\(x,y,x+y\)\\
\(y=z\)&\(K_1\)&\(x,z,x+z\)\\
\bottomrule
\end{tabular}
\end{center}
In each row the vectors are distinct and nonzero since
a second indicated degeneracy would force zero. Use all
four points of this plane. Add a fifth point outside the
plane in the intersection of two of the three other kernels,
possible by the dimension bound. At the containing kernel
and those two kernels all five points fit. At the fourth
the plane fits. This again suffices, proving the bound.

\subsection{A finite random construction}

For a five-point failure in characteristic two the affine
dimension is three or four. In dimension four the chosen
forest differences are independent within each coordinate,
so their ranks sum to at least \(3\cdot5-5=10\).
In dimension three there is exactly one nonzero affine
relation, of weight four. It defines a plane and a remaining
point. Applying \eqref{eq:mark} with \(H=0\) gives
\(3\sum_i l_i\ge30-11=19\), hence \(\sum_i l_i\ge7\).
In particular a failure forces a space \(U\) with the
following intersection sums,
\[
 \sum_i\dim(U\cap K_i)\ \ge\
       \begin{cases}
             7 &\dim U=3,\\
             10&\dim U=4 .
       \end{cases}
\]

Draw five independent uniform binary maps from \(n\) to
\(d\) dimensions. For \(r=3,4\) the number of \(r\)-spaces
is at most \(2^{rn}/|\mathrm{GL}_r(\F_2)|\), by counting
ordered bases. Inside such a space the generating polynomial
for its subspaces by dimension is
\begin{align*}
 G_3(X)&=1+7X+7X^2+X^3,\\
 G_4(X)&=1+15X+35X^2+15X^3+X^4 .
\end{align*}
If the sum of intersections is at least \(j\), choose
subspaces in the five intersections with total dimension
exactly \(j\). For prescribed subspaces, the probability
is \(2^{-dj}\). The coefficients of \(X^7\) in \(G_3^5\)
and \(X^{10}\) in \(G_4^5\) are \(250\,355\) and
\(318\,995\,175\), respectively. Including noninjectivity,
a union bound for failure is therefore
\begin{equation}\label{eq:finiteprob}
     2^{n-5d}+\frac{250\,355}{168}2^{3n-7d}
              +\frac{318\,995\,175}{20\,160}2^{4n-10d}.
\end{equation}
For \(n=\lfloor(7d-11)/3\rfloor,\ d\ge14\) this is less
than one. Indeed the two exponents involving the coefficients
are at most \(-11,-24\), respectively. At \(d=16,\ n=33\)
the bound is below \(0.182\). Thus \(M(65536)\ge2^{33}\).
Since 65537 is prime, the odd case gives
\(M(65537)=65537^2<2^{33}\).

The gap can be unbounded even when the ratio of alphabet
sizes tends to one. Take \(q=2^d\) and
\(q'=3^{\lceil d\log_3 2\rceil}\) along a subsequence with
the fractional part of \(d\log_3 2\) tending to one.
Such a subsequence exists by density of irrational rotations.
Then \(q'>q,\ q'/q\to1\) and
\(M(q)/M(q')\to\infty\). These comparisons concern additive
codes over different fields. An unrestricted code can of
course be relabelled into any larger alphabet.

Finally take \(P=2,\ b=5,\ \lambda=7/3,\ M=4\) in
Lemma~\ref{lem:strict}. Its strict bounds on dimensions
three and four exclude both types of failure above. For
all sufficiently large \(d\) divisible by three this attains
dimension \(7d/3\), proving the remaining assertion of
Theorem~\ref{thm:fixed}.

\section{The First Two List-Recovery Thresholds}\label{sec:thresholds}

Here we allow \emph{any} binary linear maps
\(\pi_i:\F_2^{2d}\to\F_2^d\), even if a pair fails to determine
the input. Each \(K_i=\ker\pi_i\) has dimension at least \(d\).
For integer \(m\ge2\) write
\[
   L_m(\pi)=\max\{\card A:\card{\pi_i A}\le m
                                     \text{ for all }i\}.
\]
We count distinct inputs. For an injective code these are
distinct codewords. We shall prove Theorem~\ref{thm:first}
and its caching consequence. The proof works with a fixed
number of coordinates and increasing packet size.

\subsection{Point sets forced in every system}

We first prove that if \(b\le 2m-1\) then \(L_m\ge m+1\).
This requires a collision in each coordinate among \(m+1\)
points. Repeatedly remove two kernels with a nonzero common
vector, keeping that vector and zero as a witness for both.
Suppose \(a\) pairs were removed. The \(k=b-2a\) remaining
kernels meet pairwise only at zero. If \(k>0\), take a
nonzero \(x\) in one of them. Group the others in pairs.
For each pair write \(x=y+z\) in the two complementary kernels
and add the point \(y\). The pairs \(\{0,y\}\) and \(\{x,y\}\)
witness both collisions. For a remaining singleton take one
nonzero vector from it. Counting zero just once gives at most
\[
         1+a+\left\lceil(k+1)/2\right\rceil\le m+1
\]
points, also a valid bound when \(k=0\). Pad to exactly \(m+1\).
Coincidences between different witnesses only reduce the
number of points needed.

For \(m+2\) points we need two units of loss in the number
of distinct answers at every coordinate. Two disjoint pairs
with equal answers within each pair suffice, as do three
points with one common answer. A binary affine plane supplies
two disjoint pairs for each of its three nonzero directions.
The following constructions count only the points needed to
witness these losses. Subsequent padding preserves them.

\begin{lemma}[Two collisions per label]\phantomsection\label{lem:planes}
Suppose \(d\ge2\). For \(b\ge5\) there is a set of at most
\(\lceil(5b+9)/6\rceil\) points witnessing two units of loss
at each label. For \(b=4\), six points suffice.
\end{lemma}

\begin{IEEEproof}
Any two given distinct points can be completed to a plane
meeting two prescribed kernels in nonzero directions.
Translate one point to zero and write the other as \(x\).
If the kernels meet nontrivially, include a common direction,
completing arbitrarily if that direction is \(x\).
Otherwise they are complementary. Split \(x\) between them
and use the two summands, or, if a summand vanishes, add
any nonzero vector in the other kernel. In particular three
labels can be served by four points, by starting with a
direction from the first kernel. Four or five can be served
by six points, by completing another plane on an existing pair.

\emph{Adding six labels.}
Given two distinct points, five further points suffice to
witness the losses for any six new labels. If two kernels
meet nontrivially, take a direction in their intersection.
A plane through the first point with that direction can meet
two further kernels by the preceding construction. It uses
at most three new points. Complete a pair to a plane for
the last two labels with at most two more.

Otherwise all six kernels are pairwise complementary.
Translate the given pair to \(0,x\), and order the six
kernels so that \(x\notin K_1\cup K_4\). This is possible
since at most one contains \(x\). Write
\(x=y+z\) with \(y\in K_1,\ z\in K_4\). Both are nonzero.
Complete \(0,y\) to a plane for \(K_2,K_3\), giving the
first three labels. Complete \(x,y\) to a plane for \(K_5,K_6\),
giving the other three since \(x+y=z\). The common point \(y\)
and two further points on each plane cost at most five points.

\emph{Ten labels.}
Ten points suffice. If two kernels meet nontrivially, the
four-label plane above and the six-label construction use at
most nine points. Otherwise group nine labels into three
triples. Choose a nonzero answer at label ten. In the first
kernel of each triple there is a unique vector giving that
answer, by complementarity. The three vectors are distinct
and nonzero. Complete each pair consisting of zero and one
of the vectors to a plane for its triple. The three planes
use at most ten points in total and the three selected vectors
give the two required losses at the last label.

For \(b=6j+v\), \(0\le v<6\), use the following initial
sets, then apply the six-label construction repeatedly.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(v\) &0&1&2&3&4&5\\
\midrule
Initial labels &0&1&2&3&10&5\\
Initial points &2&3&4&4&10&6\\
\bottomrule
\end{tabular}
\end{center}
For one label choose three distinct vectors in its kernel.
The column for \(v=4\) uses \(b\ge10\), with \(b=4\)
already handled. These counts give the stated ceiling.
\end{IEEEproof}

For \(m\ge4\), if \(5b\le 6m+3\), the lemma uses at most
\(m+2\) points. Padding gives \(L_m\ge m+2\). These arguments
only require a source with at least \(m+2\) points and kernels
of dimension at least two.

\subsection{Repeated directions over the binary field}

For the rest of this section use Lemma~\ref{lem:strict} with
\(P=2,\ \lambda=2,\ M=m+1\). On a line \eqref{eq:strict}
says at most one kernel can contain its nonzero point.
Hence any two kernels are disjoint outside zero and have
dimension exactly \(d\) by the rank bound. They are pairwise
complementary. The strict inequality is essential for the
following count.

For a set \(A\) of \(s\) distinct binary vectors let \(r_A\)
be its affine dimension, and let \(t=s-1-r_A\). Thus \(t\)
is the dimension of its affine relation space, the kernel
of the matrix with columns \((1,x)\), \(x\in A\).
Call a direction repeated if it is the sum of two distinct
unordered pairs of points of \(A\). These pairs are disjoint
and their four points form an affine plane.

\begin{lemma}[Repeated directions]\phantomsection\label{lem:repeat}
Suppose \eqref{eq:strict} holds through dimension \(r_A\).
At most \(3t\) kernels contain a repeated direction of \(A\).
\end{lemma}

\begin{IEEEproof}
Consider all weight-four vectors of the affine relation
space. They generate a space of dimension at most \(t\).
We partition these vectors into groups whose spans form
a direct sum, so that a group of span dimension \(u\) uses
at most \(2u+2\) coordinates in its union of supports.

Process the vectors in any order. A vector independent of
the previous ones starts its own group. Otherwise decompose
it in the direct sum of the current spans and merge the
groups giving the \(k\) nonzero terms, including the new
vector in the merged group. Every nonzero affine relation
has weight at least four since the points are distinct.
The \(k\) terms therefore have total weight at least \(4k\),
but their binary sum has weight four. Their supports overlap
with a loss of at least \(2k-2\) from the sum of their sizes
to the size of their union. Indeed a coordinate appearing
\(j\ge1\) times contributes \(j-1\ge\lfloor j/2\rfloor\)
to this loss. The unions of supports of the whole groups
lose at least as much. For merged dimension \(u\) the new
support thus has size at most \(2u+2k-(2k-2)=2u+2\).
Directness is preserved since the new vector was dependent.

For one group, the difference space of the points in its
support has dimension at most \(2u+2-1-u=u+1\), by its
\(u\) independent affine relations. By \eqref{eq:strict}
at most \(2u+1\le3u\) kernels meet this difference space
nontrivially. Every repeated direction belongs to such a
space by its four-point relation. Sum over groups.
\end{IEEEproof}

\begin{IEEEproof}[Proof of Theorem~\ref{thm:first}]
Use Lemma~\ref{lem:strict} with \(M=m+1\). If a set of
\(m+1\) points has at most \(m\) answers at each label,
every kernel meets its difference space nontrivially.
The dimension of that space is at most \(m\), forcing
\(b<2m\). Together with the first point construction this
settles the threshold for \(m+1\) points.

Now take \(s=m+2\) points with at most \(m\) answers per
label, and put \(r_A=m+1-t\). Again every kernel meets
the difference space. If the intersection has dimension
one, at least two distinct pairs must have the same nonzero
difference in that kernel. Indeed all fibers on \(A\)
then have size at most two. Lemma~\ref{lem:repeat} bounds
the number of these kernels by \(3t\). Hence
\[
        b\le 2r_A-1,\qquad 2b-3t\le 2r_A-1 .
\]
Equivalently \(2t\le2m+1-b\) and \(2b\le2m+1+t\).
Eliminating \(t\) gives \(5b\le6m+3\). Lemma~\ref{lem:planes}
proves the converse. A larger set contains a subset of the
required size, so these exclusions prove the sharp bounds.
\end{IEEEproof}

\subsection{Four-symbol lists at every packet size}

The middle regime of \eqref{eq:first} at \(m=4\) can be
resolved for every packet size. The proof below includes two finite enumerations. We
specify their loops and counts. The general results of
this paper have analytic proofs.

\begin{proposition}[Six and seven coordinates]\phantomsection\label{prop:small}
For \(b\in\{6,7\}\), over all binary linear packet maps,
\begin{equation}\label{eq:middle}
        \min L_4=
          \begin{cases}
                16,&d=2,\\
                 8,&d=3,\\
                 5,&d\ge4 .
          \end{cases}
\end{equation}
For \(d\ge3\) the minimum is attained with pairwise
recovery. For \(d\ge4\) take the following six coordinates
over \(\F_{2^d}\), adding \(x+(\alpha+1)y\) when \(b=7\),
\begin{equation}\label{eq:smallcode}
\begin{aligned}
 & y,\quad x,\quad x+y,\quad x+\alpha y,\\
 & x+(\alpha^2+\alpha)y,\quad x+(\alpha^2+\alpha+1)y .
\end{aligned}
\end{equation}
At \(d=4,5,6\) take \(\alpha\) to be a root of
\(X^4+X+1,\ X^5+X^2+1,\ X^6+X+1\), respectively.
For \(d\ge7\) any element of degree \(d\) over \(\F_2\)
works.
\end{proposition}

\begin{IEEEproof}
At \(d=2\) the lists can include the entire alphabet.
We first show that \(L_4\le8\) whenever six coordinates
have pairwise recovery. Suppose nine points are covered.
At each coordinate at least six pairs collide, with equality
only for class sizes \(3,2,2,2\). Since \(6\cdot6=\binom92\)
and each pair collides at most once, equality is forced at
every coordinate. The sum of the nine points has the answer
of the triple at every coordinate, by binary linearity.
If it is a new point it agrees with three old points at
each of six coordinates, requiring 18 distinct old points.
If it is one of the nine, it agrees with two other points
at each coordinate, requiring 12 distinct others.
Both are impossible.

\emph{Three-bit packets.}
If two kernels have a common nonzero vector, complete its
pair with zero to a plane meeting two further kernels by
Lemma~\ref{lem:planes}. Call the plane \(P\).
For each of the at most three remaining kernels \(K_i\)
disjoint from \(P\) outside zero, \(P+K_i\) has codimension
at most one in the six-dimensional source. Their intersection
contains \(P\) and has dimension at least three. Extend \(P\)
to a three-space there. Every image now has dimension at most
two, giving eight points.

Otherwise normalize the first three outputs to \(y,x,x+y\)
using the first two as coordinates and absorbing the
invertible coefficients of the third. Recode the remaining
outputs to \(x+My\). Enumerate the \(8^3\) binary matrices
by the images of \(1,2,4\), extending by exclusive-or in
binary notation. Retain \(M\) if \(Mv\notin\{0,v\}\)
for all \(1\le v\le7\). Among the 48 retained matrices
take unordered \((b-3)\)-subsets whose members differ
pairwise on every nonzero vector. There are 160 such triples
and 120 quadruples. For each subset write \(K_i\) for the
resulting kernels in order and run this test.
\begin{enumerate}
\item Loop over \(a,b',c\) nonzero in \(K_1,K_2,K_3\),
respectively. Form \(U\) from their eight subset sums.
\item Accept the subset if some such \(U\) has size eight
and every remaining kernel meets \(U\) nontrivially.
\end{enumerate}
The accepting counts are 160 and 120. Each image of the
witness space has dimension at most two. Combining with
the nine-point exclusion proves the middle line.

\emph{At least four bits.}
The distinct slopes in \eqref{eq:smallcode} give pairwise
recovery. The first point construction in this section gives
\(L_4\ge5\) at every such size. To exclude six inputs, label
them \(0,\ldots,5\), translate the first to zero, and use
the following rank test for the first six coordinates.

At each coordinate choose two disjoint colliding pairs
or a triple of equal answers. In the latter case mark all
three edges of the triangle. Edges cannot occur at two
coordinates. For each pattern of six edge sets in coordinate
order form twelve homogeneous equations on the remaining
ten scalar entries of the six inputs. For a marked pair
\(i,j\) and finite slope \(a\) its equation is
\[
             x_i+x_j+a(y_i+y_j)=0.
\]
For the first coordinate use \(y_i+y_j=0\). Take both
edges of a matching or the lexicographically first two
of a triangle. Rank ten excludes the pattern.

Here is the complete pattern enumeration. Number the 15
edges in lexicographic order from zero. Identify a set of
edges with the sum of the corresponding powers of two.
Start with no used edges and all 720 vertex permutations.
At each of six levels loop over the 45 two-edge matchings
and 20 triangles. Skip any set intersecting a used edge,
or having a smaller image under a current permutation.
For each retained set recurse with its edges added and only
the current permutations preserving that set. This retains
one representative per orbit because each step uses the
stabilizer of the entire ordered prefix.

There are \(38\,400\) patterns without triangles, \(17\,100\)
with one, \(2340\) with two and \(120\) with three. Four
triangles would require more than 15 edges. For each of the
\(57\,960\) patterns, Gaussian elimination gives rank ten
in all three fields specified for \(d=4,5,6\). Reduce binary
polynomial coefficients by the corresponding field polynomial.
The accompanying code in \texttt{anc/} implements both enumerations.

For each pattern the two rows from the first coordinate
are independent, since their edges are distinct. In the
four-bit computation extend them to a nonsingular ten-row
minor. Replace \(\alpha\) by an indeterminate in these same
rows. The determinant is a nonzero binary polynomial since
it was nonzero at the four-bit specialization. Only the
five \(y\)-columns involve the indeterminate and the first
two rows use two such columns with constant coefficients
in every nonzero determinant term. The degree is thus at
most \(2(5-2)=6\). No element of degree at least seven can
be a root. This proves the last line of \eqref{eq:middle}.
\end{IEEEproof}

An independent check at \(d=4\) uses four-element lists
for \(x,y\). Pad to these sizes and view their product
as a grid. The substitution \((x,y)\mapsto(ax+c,ay+e)\)
for \(a\ne0\) preserves all collision patterns. Choose
representatives for the \(x\)-list under scaling and
translation and for the \(y\)-list under translation alone.
There are 10 and 140 representatives respectively, obtained
by repeatedly removing the orbit of the first remaining
four-set. None of the \(1400\binom{16}{6}\) six-subsets of
these grids has at most four symbols in every coordinate.

For an explicit successful set write field elements in
the basis \(1,\alpha,\alpha^2,\alpha^3\) with the least
significant bit first. For both lengths the five points
\[
       (0,0),\quad(1,0),\quad(0,1),\quad(9,13),\quad(5,13)
\]
use at most four answers per label. The slope written \(8\)
is injective on this set.

\subsection{Consequences for caching and code rate}

We now use a system \(\AAc\) with pairwise complementary
kernels as a family of possible linear requests. A uniform
source has \(N\) independent copies of \(\F_2^{2d}\).
A receiver caches a description of at most \(C\) bits before
learning the requested label. For label \(i\) the sender can
provide another \(R_i\) bits. The receiver must reconstruct
the \(N\) values of \(\pi_i\) from the cache, the label and
the second description. All maps are arbitrary deterministic
functions and all budgets are totals for the block.
Only one label is requested. Write \(P_{\AAc}(N,C,\mathbf R)\)
for the largest probability that the same input would be
decoded correctly for every possible label. At a given
cache value, the successful inputs have at most \(2^{R_i}\)
distinct answers at label \(i\), and any such lists can be
indexed by the private messages.

\begin{corollary}[Exact joint probabilities]\phantomsection\label{cor:small}
Let \(m=2^R\ge4\), \(R_i=R\) for all labels and
\(0\le C\le 2dN-2R\). For all sufficiently large \(d\),
among systems with pairwise complementary kernels the
minimum of \(2^{2dN-C}P_{\AAc}(N,C,R\one)\) is
\[
 \begin{cases}
 m,& b\ge2m,\\
 m+1,& (6m+3)/5<b<2m.
 \end{cases}
\]
For \(5b\le6m+3\) it is at least \(m+2\).
One system realizes the two exact regimes at every \(N\)
and on all applicable subfamilies, for all \(m\) in any
fixed finite range.
\end{corollary}

\begin{IEEEproof}
The strict bounds apply to every repetition and subfamily.
For the lower bounds take the indicated number \(s\) of
points supplied by the constructions, with \(s\le m+2\).
There is a binary linear map to \(2R\) bits injective on
these points. A uniform map has expected number of colliding
pairs at most \(\binom{m+2}{2}/m^2<1\) when \(m\ge4\).
The kernel has size at least \(2^{2dN-2R}\). Translating
the set by distinct kernel elements gives disjoint sets,
each with the same list sizes. Assign \(2^C\) of them
distinct cache values and index their answers. The upper
bounds now follow from counting. For a range of \(m\)
use the largest required cutoff in Lemma~\ref{lem:strict}.
\end{IEEEproof}

For either length in \eqref{eq:smallcode} at \(d=4\),
\(N=1,C=4,R_i=2\) give success
exactly \(5/16\). The map \(x+8y\) is injective on the five
displayed points, so its 16 kernel translations yield 80
distinct successful inputs out of 256. More generally for
\(b=6,7\), \(d\ge4\), any \(N\) and \(C\le2dN-4\), these
systems give
\begin{equation}\label{eq:affine}
      P_{\AAc}=5\cdot 2^{C-2dN},\qquad
      P_{\rm affine}=4\cdot 2^{C-2dN}
\end{equation}
at a total of two private bits per label. Indeed the rank
test still excludes six inputs, since every scalar block
must satisfy the same twelve equations. The five-point
construction and the packing proof of
Corollary~\ref{cor:small} apply at every length. For affine
codes, the successful set in a cache cell is empty or affine
and therefore has size at most four. To attain four, leave
two input bits for the private answers and cache or guess
all remaining input bits. The factor \(5/4\) in \eqref{eq:affine}
uses fixed total private budgets as \(N\) increases.

The statements for \(m\) or \(m+1\) successful inputs also
give sharp thresholds when only some labels share the least
budget \(R\) and the rest have at least \(R+1\) bits.
Only the former labels constrain a set of size at most
\(m+2\), so their number replaces \(b\), provided it is at
least four. For \(m=2\) the first threshold is \(b=4\),
with the same argument using a two-point set.

For a code of size \(q^2\) over \(b\) packets of alphabet
size \(q=2^d\), the rate in packets is \(2/b\).
The least length of a binary linear code guaranteeing output
list size at most \(m+1\) for input lists of size \(m\ge4\)
is therefore
\begin{equation}\label{eq:length}
            b_{\rm lin}(m)=\left\lfloor\frac{6m+3}{5}\right\rfloor+1
\end{equation}
for all sufficiently large \(d\). Pairwise recovery can be
required without increasing this length.

\begin{proposition}[A nonlinear comparison]\phantomsection\label{prop:nonlin}
For fixed \(m\ge4\) and \(b=m+2\), all sufficiently large
\(q\) admit a systematic, possibly nonlinear code of size
\(q^2\) with output list size at most \(m+1\) for input lists
of size \(m\). Every pair containing its first coordinate
determines the input.
\end{proposition}

\begin{IEEEproof}
Use \(x,y\in[q]\) as the first two coordinates, and for
each \(i\ge3\) use \(\sigma_{i,x}(y)\), with independent
uniform permutations indexed by \(i,x\). Consider a fixed
set \(A\) of \(s=m+2\) input pairs with at most \(m\) distinct
values of \(x\) and at most \(m\) of \(y\). The bad event is
that each remaining coordinate also takes at most \(m\) values
on \(A\). For a single such coordinate, at most
\(\binom qm m^s\) assignments of its \(s\) outputs have this
property. Each assignment has probability at most
\((q-s+1)^{-s}\) by revealing values without replacement
within each row. Independence across coordinates bounds the
event probability by \(O_m(q^{-2m})\).

Two events use disjoint random variables whenever their
sets of rows are disjoint. For any specified row, at most
\(O_m(q^{2m-1})\) candidate sets involve it, by choosing
up to \(m-1\) further rows, up to \(m\) columns and a subset
of this bounded grid. Thus the maximum dependency degree
is \(O_m(q^{2m-1})\). The symmetric Lov\'asz local
lemma~\cite{EL} avoids every event for sufficiently large
\(q\). The permutation property proves the recovery assertion.
\end{IEEEproof}

For \(m=8\), ten coordinates suffice in this comparison,
while eleven are necessary and sufficient for binary linear
maps. More generally, the ratio of the best binary linear
rate to the rate of this nonlinear construction tends to
\(5/6\) as \(m\) increases, with the packet length taken
sufficiently large for each \(m\). The comparison is within
the class of codes of size \(q^2\). It does not require
recovery from every pair for the nonlinear construction
and does not assert that its rate is optimal.

\section{Conclusion}

With one or two extra outputs, the list-recovery rates of
additive codes are controlled by at most three collisions
per coordinate. The rates can distinguish ordinary from
average-radius recovery even for a fixed positive error
fraction. Both exceptional pairs of list sizes have output
cap four. With two input symbols the field characteristic
also matters. These distinctions hold even when arbitrary
dependencies among the linear observations are allowed.

For larger output lists, a natural question is which
dimensions constrain directions that remove four or more
symbols under projection. The two levels of
Lemma~\ref{lem:loss} correspond to exactly the losses needed
here. Additional levels would have to account for several
dependent differences in a single coordinate. At fixed
length, it would also be useful to give smaller deterministic
realizations of the strict intersection inequalities, or to
determine the minimum recovered list size below the second
threshold of Theorem~\ref{thm:first}.

\section*{Acknowledgment}

OpenAI Codex was used extensively throughout the paper to
develop mathematical arguments, construct examples, search
and summarize related work, draft and revise the text, prepare
the figures, write the verification programs and check the
calculations. This includes the rate formulas, their derivations
and proofs, the strict intersection argument and the finite
thresholds. The general theorems are proved analytically.
Proposition~\ref{prop:small} includes finite enumeration.
The programs do not constitute formal verification.
The author assumes responsibility for the contents of this paper.

\end{document}